\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx}
\usepackage{placeins}
\usepackage[hidelinks,bookmarks=false]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\rank}{rk}
\DeclareMathOperator{\si}{si}
\DeclareMathOperator{\Aut}{Aut}
\newcommand{\F}{\mathbb{F}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\PG}{\mathrm{PG}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\hypersetup{
  pdftitle={Stanley's Pure O-Sequence Conjecture for All Finite Rank-Five Matroids},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Matroid h-vectors, pure O-sequences, Stanley's conjecture, rank-five matroids},
  pdfkeywords={Stanley conjecture, matroid h-vector, pure O-sequence, Oh fibre system, Macaulay inequalities, rank-five matroids}
}

\title{Stanley's Pure \(O\)-Sequence Conjecture\\for All Finite Rank-Five Matroids}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 11, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that the \(h\)-vector of the independence complex of every finite rank-five matroid is a pure \(O\)-sequence.
In rank five a basis admits compatible coparking fibres precisely when it avoids a marked eight-element binary restriction \(R_8\).
We give a catalogue-free proof of this criterion. If every basis of the simplification meets the obstruction, we show that its cogirth is at least six.
For a rank-\(r\) matroid of cogirth \(c\ge2\), we prove the sharp inequality \((c-1)h_{r-1}\le r h_r\).
Together with a circuit decomposition, this bound gives nonnegative first differences for every contraction of the simplification in the obstructed case.
Shadow estimates and a triangle induction preserving a spanning \(R_8\) give the Macaulay bounds needed to construct nested monomial ideals.
These ideals realize the \(h\)-vector for arbitrary parallel multiplicities.
The proof uses three finite enumerations. A Lean~4 proof of the main theorem replaces the two fibre enumerations by a direct construction.
\end{abstract}

\section{Introduction}\label{sec:intro}

Stanley \cite{Stanley} conjectured in 1977 that the \(h\)-vector of a matroid independence complex is the degree sequence of a finite divisor-closed set of monomials whose maximal elements all have the same degree.
Such a sequence is called a \emph{pure \(O\)-sequence}.
The conjecture remains open in general. For arbitrary matroids it was known through rank four \cite{DKK,HSZ,KS}.
Other known cases include cographic matroids \cite{Merino}, lattice-path and cotransversal matroids \cite{Schweig,OhCotrans}, paving matroids \cite{MNRV}, matroids of Cohen--Macaulay type at most five \cite{CKV}, and matroids of corank two or on at most nine elements \cite{DKK}.
In rank five our earlier results cover all binary matroids \cite[Theorem~1]{WPBinary} and all matroids with no \(F_7^*\) minor \cite[Corollary~3.2]{WPBasis}.

\begin{theorem}\label{thm:main}
For every finite matroid \(M\) of rank five, the \(h\)-vector of its independence complex is a pure \(O\)-sequence.
\end{theorem}

The theorem allows loops and arbitrary parallel multiplicities and imposes no representability assumption.
Oh's approach is to seek a system of compatible monomial order ideals, called \emph{fibres}, relative to a chosen basis.
Such a system gives a pure realization of the \(h\)-vector \cite[Theorem~4.10]{Oh}.
Pullagurla \cite[Proposition~6]{Pullagurla} identified the unique matroid on at most eight elements having a basis that admits no fibre system.
It is a series extension of \(F_7^*\). We write \(R_8\) for this matroid and distinguish the basis displayed in Section~\ref{sec:r8}.
Our earlier fixed-basis criterion \cite[Theorem~3.1]{WPBasis} says that a basis of a rank-five matroid admits fibres exactly when it avoids that marked restriction.

A change of basis can remove the obstruction even in \(R_8\) itself.
In \(\PG(4,2^k)\) for \(k\ge1\), however, every basis extends to a marked \(R_8\) in a copy of the geometry over the prime field.

\subsection*{Outline of the proof}

Let \(P=\si(M)\). A marked \(R_8\) projects from \(M\) to \(P\) and lifts at any prescribed representatives of its basis, since \(R_8\) is simple.
The structural argument needs an obstruction at \emph{every} basis of \(P\). The later deletion induction needs only a \emph{single} spanning copy, even if the deletion has an avoiding basis.

\emph{An avoiding basis.}
Section~\ref{sec:prelim} gives a self-contained proof of Oh's fibre-system theorem in arbitrary rank.
Inclusion--exclusion on series classes gives the degree polynomial, and a decomposition into boxes shows that each monomial extends to the required degree.
Section~\ref{sec:case1} rederives the fixed-basis criterion. The triple enumeration starts from simple rank-three geometries.
For quadruples with short supports, the earlier proof \cite{WPBasis} used the Mayhew--Royle catalogue \cite{MR}.
Here a short support determines a hyperplane on six or seven elements in the rank-four dual.
We generate that hyperplane from rank-three geometries and add the remaining points by modular cuts.
A single ordering of the nonbasis elements makes the fibre choices agree on common faces.

\emph{An obstruction at every basis.}
Section~\ref{sec:cogirth} shows that in this case \(P\) is \(3\)-connected and its cogirth \(c^*(P)\), the minimum size of a cocircuit, is at least six.
For a hyperplane with five outside points, the marked restrictions would impose incompatible conditions on a family of set partitions.
A finite enumeration excludes that family.

We now use the parallel-extension lemma from our work on binary matroids \cite[Lemma~1]{WPBinary}.
For each independent set \(I\) in \(P\), take the first differences of the \(h\)-vector of \(P/I\).
The lemma asks for these differences to be \(O\)-sequences whose compressed ideals nest when \(I\) grows.
Contraction preserves the lower bound on cogirth. The activity bound of Section~\ref{sec:harris} and a decomposition over circuits give the required signs and the comparisons between contractions.

It remains to prove Macaulay growth. In coloopless ranks three and five, Swartz's \(g\)-element theorem \cite{Swartz2003} gives the cubic and quartic bounds, respectively \cite[Theorem~6.1]{Swartz2004}.
For the quartic bound in rank four we count the shadows contributed by lines and then add parallel elements (Section~\ref{sec:rank4}).
For the quintic bound in rank five, triangles in the same plane can have overlapping shadows. We remove a point of a triangle and keep a fixed spanning \(R_8\) in the deletion. It controls the signs needed to combine the deletion and contraction terms, even when the ambient matroid is nonrepresentable (Section~\ref{sec:quintic}).
Section~\ref{sec:lift} assembles the resulting ideals for all parallel multiplicities.
Section~\ref{sec:verify} explains the finite enumerations and how the formal proof treats the same obstructions.

\section{Matroid \(h\)-vectors, Macaulay bounds, and Oh fibre systems}\label{sec:prelim}

Let \(M\) be a finite matroid of rank \(r\) on \(E\), with rank function \(\rank_M\), closure \(\cl_M\), and \(f_i(M)\) independent sets of size \(i\), including \(f_0(M)=1\). Loops do not affect these counts; parallel elements are counted with their multiplicities. The \(h\)-polynomial is
\begin{equation}\label{eq:hpoly}
 H_M(t)=\sum_{i=0}^{r}f_i(M)t^i(1-t)^{r-i}
       =\sum_{j=0}^{r}h_j(M)t^j.
\end{equation}
Equivalently, \(H_M(t)=t^rT_M(1/t,1)\), where \(T_M\) is the Tutte polynomial. Deleting a loop or contracting a coloop leaves \(H_M\) unchanged. Its degree is \(r\) minus the number of coloops, and \(h_1\) is the number of nonloops minus \(r\) in positive rank. We omit trailing zeros in calling \(h(M)\) a pure \(O\)-sequence: a sequence \((h_0,\dots,h_d)\), \(h_d>0\), must count by degree a finite order ideal of monomials all of whose maximal elements have degree \(d\).

Set \(g_0(M)=1\) and \(g_j(M)=h_j(M)-h_{j-1}(M)\) for \(1\le j\le r\). Then
\[
 \sum_{j=0}^{r}g_j(M)t^j\equiv(1-t)H_M(t)\pmod{t^{r+1}},
 \qquad
 g_j(M)=\sum_{i=0}^{j}(-1)^{j-i}\binom{r+1-i}{j-i}f_i(M)
 \quad(0\le j\le r).
\]
Negative subscripts contribute zero. To \emph{clip the top} of \((a_0,\dots,a_d)\) is to replace \(a_d\) by \(\max(0,a_d)\), leaving every earlier entry unchanged.

For \(d\ge1\), write \(F_d(a)=a^{\langle d\rangle}\) for Macaulay's raising operator. Set \(F_d(0)=0\); for \(a>0\) use the greedy expansion
\[
 a=\sum_{i=k}^{d}\binom{a_i}{i},\qquad
 a_d>a_{d-1}>\cdots>a_k\ge k\ge1,\qquad
 F_d(a)=\sum_{i=k}^{d}\binom{a_i+1}{i+1}.
\]
Macaulay's theorem \cite{Macaulay} (see also \cite{BMMNZ}) says that \((1,c_1,\dots,c_r)\) is an \(O\)-sequence if and only if all entries are nonnegative integers and \(c_{j+1}\le F_j(c_j)\) for \(1\le j<r\). Equivalently, it is the Hilbert function of a standard graded Artinian algebra. Order degree-\(j\) monomials in \(x_1,x_2,\dots\) by colex on their weakly increasing index tuples, comparing from the right. For an \(O\)-sequence, the initial segments \(L_j(c_j)\) form a \emph{compressed} order ideal. Thus entrywise inequalities between two \(O\)-sequences give containment of their compressed ideals on the same alphabet.

For a positive-rank matroid the \emph{cogirth} is
\[
 c^*(M)=\min_{H\text{ hyperplane of }M}|E(M)\setminus H|,
\]
the girth of \(M^*\). The cocircuits of \(M/X\) are the cocircuits of \(M\) disjoint from \(X\), so \(c^*(M/X)\ge c^*(M)\) if \(M/X\) has positive rank. In particular, \(c^*(M)\ge2\) means that \(M\) is coloopless, and every positive-rank contraction of a coloopless matroid is coloopless.

\subsection*{Fibre systems}

We use the framework of Oh \cite[\S 4]{Oh}, proving the properties needed here. Write \(\N=\{0,1,2,\dots\}\) and \(|a|=\sum_i a_i\). We will use three elementary facts. First, \(x\) is a coloop precisely when it belongs to no circuit. For \(x\notin U\) the contraction rank formula gives
\[
 \rank(N/U)-\rank((N/U)\setminus x)
   =\rank(N)-\rank(N\setminus x),
\]
so contraction preserves the coloop status of each remaining element. Second, if \(U\) is independent, the sets containing \(U\) contribute \(t^{|U|}H_{N/U}(t)\) to \(H_N(t)\). Third, deleting a loop or a coloop leaves \(H_N\) unchanged, whereas for a nonloop, noncoloop \(e\),
\[
 H_N(t)=H_{N\setminus e}(t)+tH_{N/e}(t).
\]
This proves nonnegativity by induction. After removing coloops, the contraction term in positive rank has a positive top coefficient by induction as well; hence \(\deg H_N=\rank(N)-\#\{\text{coloops of }N\}\).

Fix a basis \(B\) of \(M\) and put \(R=E\setminus B\). For \(i\in R\), let \(C_i\) be the fundamental circuit and \(P_i=C_i\setminus\{i\}\) its basis support. Set
\[
 \Gamma(x)=\{i\in R:x\in P_i\}\quad(x\in B),\qquad
 P(S)=\bigcup_{i\in S}P_i,\qquad p(S)=|P(S)|.
\]
A \emph{stratum} is a nonempty \(S\subseteq R\). In
\(A_S=\bigcup_{i\in S}C_i=S\sqcup P(S)\), distinguish the elements belonging to just one of these circuits. They form the disjoint union \(U_S=\bigsqcup_{i\in S}W_i(S)\) of the \emph{private blocks}
\[
 W_i(S)=\{i\}\cup\{x\in B:\Gamma(x)\cap S=\{i\}\}.
\]
The \emph{baseline} \(b_S\in\N^S\) records their sizes:
\[
 b_S(i)=|C_i\cap U_S|=|W_i(S)|=1+|P_i\cap U_S|\ge1,
 \qquad |b_S|=|U_S|.
\]
Call \(S\) \emph{dead} if \(U_S\) is independent and \emph{live} otherwise. At a dead stratum let \(K_S=(M\mid A_S)/U_S\) and \(d_S=\rank(K_S)\).

A vector \(a\in\N^R\) \emph{fires} \(T\ne\varnothing\) if \(a|_T\ge b_T\) coordinatewise. For \(\varnothing\ne T\subsetneq S\) put \(g_{T,S}=b_T-b_S|_T\). The role of a fibre is to prescribe the allowed exponents above the baseline, without invalidating prescriptions already made on smaller strata. More precisely \cite[Definitions~4.6 and~4.9]{Oh}:
\begin{itemize}
\item A \emph{fibre} \(F_S\subseteq\N^S\) at a dead stratum is a pure order ideal generated in degree \(d_S\) with degree sequence \(h(K_S)\). It must satisfy the following compatibility condition: for \(m\in F_S\) and \(\varnothing\ne T\subsetneq S\), if \(b_S+m\) fires \(T\), equivalently \(m|_T\ge g_{T,S}\), then \(T\) is dead and \(m|_T-g_{T,S}\in F_T\).
\item A \emph{fibre system} \(\mathcal F\) assigns such fibres simultaneously to all dead strata. A basis carrying a fibre system is \emph{Oh-good}.
\end{itemize}
Let \(P^*(\mathcal F)\subseteq\N^R\) consist of the vectors \(a\) for which every fired stratum \(T\) is dead and \(a|_T-b_T\in F_T\).

\begin{lemma}[Stratum invariants, rank-zero fibres, and peak compatibility]\label{lem:strata-basic}
Let \(M\) be a finite matroid with basis \(B\) and \(R=E\setminus B\).
\begin{enumerate}
\item For every dead stratum \(S\subseteq R\), \(K_S=(M\mid A_S)/U_S\) is coloopless of rank
\(d_S=p(S)-|U_S|=|A_S\setminus U_S|-|S|\ge0\) and corank \(|S|\). Every singleton \(\{i\}\) is live. Whenever \(\varnothing\ne T\subseteq S\), we have \(b_T\ge b_S|_T\) (so \(g_{T,S}\in\N^T\) for \(T\subsetneq S\)), and firing is closed under union.
\item If \(S\) is dead with \(d_S=0\), then \(F_S=\{\mathbf0\}\) is a valid fibre for any assignment of fibres on dead proper substrata.
\item For a pure order ideal \(F_S\subseteq\N^S\) of degree \(d_S\) with degree sequence \(h(K_S)\), firing compatibility holds for all \(m\in F_S\) if and only if it holds for all maximal (degree-\(d_S\)) elements of \(F_S\).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The independent set \(P(S)\) spans \(A_S\), and every element of \(A_S\) belongs to some circuit \(C_i\subseteq A_S\). Thus \(M\mid A_S\) has rank \(p(S)\) and is coloopless. Contracting the independent set \(U_S\) gives the asserted rank and corank without introducing coloops. For a singleton, \(U_{\{i\}}=C_i\) is dependent, even if \(i\) is a loop. The inclusion \(W_i(S)\subseteq W_i(T)\) for \(i\in T\subseteq S\) gives the baseline inequality. If \(a\) fires \(T_1,T_2\), then for \(i\in T_1\cup T_2\) choose \(j\) with \(i\in T_j\); now \(a_i\ge b_{T_j}(i)\ge b_{T_1\cup T_2}(i)\).

(2) Here \(H_{K_S}=1\). If \(b_S\) fires a proper \(T\), then \(b_T=b_S|_T\). The private-block inclusions are therefore equalities on \(T\), giving \(U_T\subseteq U_S\). Thus \(T\) is dead and its residual \(\mathbf0\) belongs to \(F_T\), since \(h_0(K_T)=1\).

(3) Choose a maximal \(m'\ge m\) in \(F_S\). Every face fired at \(b_S+m\) is fired at \(b_S+m'\); its residual at \(m\) is nonnegative and bounded by its residual at \(m'\). Downward closure of \(F_T\) proves sufficiency, and necessity is immediate.
\end{proof}

Parts~(2) and~(3) correspond to \cite[Lemmas~4.8 and~4.11]{Oh}. We next prove \cite[Theorem~4.10]{Oh}.

\begin{theorem}[Fibre-system purity theorem]\label{thm:oh}
Let \(M\) be any finite matroid of rank \(r\ge0\) with basis \(B\), and let \(\mathcal F\) be a fibre system on \((M,B)\). Then \(P^*(\mathcal F)\subseteq\N^{E\setminus B}\) is a finite pure order ideal generated in degree \(d=r-\#\{\text{coloops of }M\}\) whose degree polynomial equals \(H_M(t)\). In particular, \(h(M)\) is a pure \(O\)-sequence.
\end{theorem}

\begin{proof}
If \(r=0\), every element is a loop with live singleton baseline \(1\). Hence \(P^*(\mathcal F)=\{\mathbf0\}\), of degree \(0=d\) and polynomial \(1=H_M\), also when the ground set is empty. Assume \(r\ge1\).

\emph{Step 1: Downward closure and finiteness.}
If \(0\le a'\le a\in P^*(\mathcal F)\), every stratum fired by \(a'\) is fired by \(a\), and \(0\le a'|_T-b_T\le a|_T-b_T\in F_T\) on that stratum. Thus \(a'\in P^*(\mathcal F)\). All baselines are positive, so \(\mathbf0\) belongs to the ideal. The live singletons give the finite bounds \(0\le a_i<b_{\{i\}}(i)=|C_i|\); in particular \(a_i=0\) at a loop.

\emph{Step 2: The degree polynomial.}
For \(Q\subseteq R\) put \(N_Q=M\mid(B\cup Q)\). Its basis \(B\) and fundamental circuits for \(i\in Q\) are unchanged, so \(\mathcal F\) restricts to a fibre system with ideal \(\mathcal P_Q\subseteq\N^Q\). Write \(G_Q(t)=\sum_{a\in\mathcal P_Q}t^{|a|}\). We show that \(G_Q\) and \(H_{N_Q}\) obey the same recursion. At \(Q=\varnothing\) both equal \(1\), since \(N_\varnothing\) is free.

Fix nonempty \(Q\), write \(W_i=W_i(Q)\), \(w_i=|W_i|=b_Q(i)\), and set \([w]_t=1+t+\cdots+t^{w-1}\). Define
\[
 J_Q(t)=
 \begin{cases}
 t^{|U_Q|}H_{K_Q}(t),&Q\text{ dead},\\
 0,&Q\text{ live}.
 \end{cases}
\]
The vectors firing \(Q\) contribute \(J_Q\): in the dead case they are exactly \(b_Q+F_Q\), by fibre compatibility. Among the remaining vectors some \(a_i<w_i\). Imposing these bounds for every \(i\) in a nonempty \(L\subseteq Q\) prevents firing any stratum meeting \(L\), since \(b_T(i)\ge w_i\) for \(i\in T\subseteq Q\). The bounded coordinates thus vary freely, independently of the vector in \(\mathcal P_{Q\setminus L}\). Inclusion--exclusion gives
\begin{equation}\label{eq:ie-fib}
 G_Q(t)=J_Q(t)+
 \sum_{\varnothing\ne L\subseteq Q}(-1)^{|L|-1}
 \left(\prod_{i\in L}[w_i]_t\right)G_{Q\setminus L}(t).
\end{equation}

The matroid counterpart of the bound \(a_i<w_i\) is the omission of at least one element of \(W_i\). Indeed, in \(N=N_Q\),
\begin{equation}\label{eq:series-class}
 \text{every circuit meeting \(W_i\) contains all of \(W_i\).}
\end{equation}
For \(x\in B\), the fundamental-circuit test gives \(j\in\cl_N(B\setminus\{x\})\) if and only if \(x\notin P_j\). For \(x\in W_i\setminus\{i\}\) this hyperplane omits exactly \(x,i\). A circuit cannot meet its complement in just one element, proving \eqref{eq:series-class}; for \(W_i=\{i\}\) the assertion is automatic.

Independent sets containing \(U_Q\) contribute zero if \(Q\) is live, and \(t^{|U_Q|}H_{N/U_Q}(t)\) otherwise. By the same hyperplane test, the elements of \(B\setminus P(Q)\) are coloops of \(N\), hence also of \(N/U_Q\). Deleting them gives \(K_Q\) in the dead case, so the contribution is \(J_Q\).

For nonempty \(L\subseteq Q\) put \(N'=N\setminus\bigcup_{i\in L}W_i\). First deleting \(L\) gives \(N_{Q\setminus L}\), of rank \(r\). By \eqref{eq:series-class} the remaining elements of the blocks indexed by \(L\) are now coloops. Thus
\[
 \rank(N')=r-\sum_{i\in L}(w_i-1),\qquad H_{N'}=H_{N_{Q\setminus L}}.
\]
For \(I'\subseteq E(N')\) and \(S_i\subsetneq W_i\), the set \(I'\sqcup\bigsqcup_{i\in L}S_i\) is independent precisely when \(I'\) is: by \eqref{eq:series-class} any circuit in this union would lie in \(I'\). The contribution from missing at least one element of each indicated block is therefore
\[
 H_{N'}(t)\prod_{i\in L}
 \sum_{k=0}^{w_i-1}\binom{w_i}{k}t^k(1-t)^{w_i-1-k}
 = H_{N_{Q\setminus L}}(t)\prod_{i\in L}[w_i]_t.
\]
Multiplication by \(1-t\) takes the inner sum to \(1-t^{w_i}=(1-t)[w_i]_t\). Inclusion--exclusion on \(W_i\not\subseteq I\) now gives \eqref{eq:ie-fib} for \(H_{N_Q}\). Induction on \(|Q|\) proves \(G_Q=H_{N_Q}\); take \(Q=R\).

\emph{Step 3: Purity.}
Union closure gives each vector in \(P^*(\mathcal F)\) a unique largest fired stratum \(S(a)\), with \(S(a)=\varnothing\) if none fires. Use the conventions \(A_\varnothing=U_\varnothing=\varnothing\), \(b_\varnothing=()\), \(F_\varnothing=\{()\}\), and \(d_\varnothing=0\). For \(S\) empty or dead, let \(\mathcal D_S\) consist of the \(c\in\N^{R\setminus S}\) such that for each nonempty \(Q\subseteq R\setminus S\) some \(i\in Q\) satisfies \(c_i<b_{S\cup Q}(i)\). Then
\begin{equation}\label{eq:stratum-prod}
 \{a\in P^*(\mathcal F):S(a)=S\}=(b_S+F_S)\times\mathcal D_S.
\end{equation}
Indeed, when \(S(a)=S\), the coordinates on \(S\) lie in \(b_S+F_S\) and already meet the baseline of every \(S\cup Q\) there. Failure to fire \(S\cup Q\) must occur in \(Q\). Conversely, a vector \((b_S+m,c)\) on the right cannot fire \(T\not\subseteq S\): it would fire \(S\cup T\) by union closure (or \(T\) itself if \(S=\varnothing\)), contrary to the definition of \(\mathcal D_S\). All fired faces within \(S\) pass by compatibility.

To understand the exterior coordinates, put \(V=R\setminus S\) and \(X_S=P(R)\setminus P(S)\). Each \(x\in X_S\) has a nonempty neighbor set \(\Gamma(x)\subseteq V\). For \(i\in Q\subseteq V\) let
\[
 \ell_Q(i)=|\{x\in X_S:\Gamma(x)\cap Q=\{i\}\}|;
 \qquad b_{S\cup Q}(i)=1+\ell_Q(i).
\]
For a permutation \(\pi=(i_1,\dots,i_k)\) of \(V\), put \(Q_j=\{i_j,\dots,i_k\}\) and \(\alpha^\pi_{i_j}=\ell_{Q_j}(i_j)\). This charges each \(x\in X_S\) to its last neighbor in \(\pi\), so \(|\alpha^\pi|=|X_S|\). We claim
\begin{equation}\label{eq:box-union}
 \mathcal D_S=\bigcup_\pi\{c\in\N^V:0\le c\le\alpha^\pi\}.
\end{equation}
If \(c\le\alpha^\pi\), take the earliest \(i_j\) of any nonempty \(Q\) in \(\pi\). Then \(Q\subseteq Q_j\), so \(c_{i_j}\le\ell_{Q_j}(i_j)\le\ell_Q(i_j)<b_{S\cup Q}(i_j)\). Conversely, for \(c\in\mathcal D_S\), choose at each step an \(i_j\) in the remaining set \(Q_j\) with \(c_{i_j}<1+\ell_{Q_j}(i_j)\). The resulting permutation has \(c\le\alpha^\pi\). For \(V=\varnothing\) use the empty permutation.

The noncoloops in \(B\) are exactly \(P(R)\), and no element of \(R\) is a coloop. Thus \(p(R)=d\) and \(|X_S|=d-p(S)\). In \eqref{eq:stratum-prod} extend \(m\) to a peak \(m'\) of \(F_S\) and \(c\) to a box peak \(\alpha^\pi\). The resulting vector lies in the same stratum class and has degree
\[
 |U_S|+d_S+|X_S|=p(S)+(d-p(S))=d.
\]
No vector in the class has larger degree. This proves purity.
\end{proof}

For the two-coordinate fibres in Section~\ref{sec:case1} we use the staircase of De~Loera, Kemper, and Klee \cite[proof of Theorem~3.1]{DKK}.
We give a self-contained generating-function proof of their construction, starting from the parallel classes of the dual.

\begin{proposition}[Explicit corank-two pure order ideal]\label{prop:corank2}
Let \(K\) be any finite coloopless matroid of rank \(d\ge0\) and corank two. Then \(h(K)\) is realized by an explicit pure two-variable order ideal generated in degree \(d\).
\end{proposition}

\begin{proof}
Put \(n=d+2\). The rank-two dual \(D=K^*\) is loopless, possibly with coloops; let its parallel classes have sizes \(n_1,\dots,n_k\), where \(k\ge2\) and \(\sum_i n_i=n\). A set \(I\) is independent in \(K\) if and only if \(A=E(K)\setminus I\) meets at least two classes. Hence
\[
 (1-t)^2H_K(t)
 =\sum_{A\text{ meeting }\ge2\text{ classes}}t^{n-|A|}(1-t)^{|A|}
 =1-\sum_{i=1}^k t^{n-n_i}+(k-1)t^n.
\]
The sum over all \(A\) is \(1\); subsets of class \(i\) contribute \(t^{n-n_i}\), and only the empty subset, of weight \(t^n\), is counted in more than one class.

Order the classes as \(E_1,\ldots,E_k\). Put \(s_0=0\) and \(s_i=n_1+\cdots+n_i\).
In the De~Loera--Kemper--Klee construction the least elements of \(E_1\) and \(E_{i+1}\) give the exponent pair \((s_i-1,n-s_i-1)\).
We take the divisor closure of the monomials
\[
 x^{s_i-1}y^{n-s_i-1}\qquad(1\le i<k).
\]
Their exponents are nonnegative and their common degree is \(n-2=d\); for \(d=0\) the ideal is \(\{1\}\). Above each \(x\)-exponent \(s_{i-1}\le a<s_i\), the largest \(y\)-exponent is \(n-s_i-1\); no \(a\ge s_{k-1}\) occurs. The degree polynomial \(L(t)\) therefore satisfies
\begin{align*}
 (1-t)^2L(t)
 &=\sum_{i=1}^{k-1}(t^{s_{i-1}}-t^{s_i})(1-t^{n-s_i})\\
 &=1-t^{s_{k-1}}-\sum_{i=1}^{k-1}t^{n-n_i}+(k-1)t^n\\
 &=1-\sum_{i=1}^k t^{n-n_i}+(k-1)t^n,
\end{align*}
since \(s_{k-1}=n-n_k\). Thus \(L=H_K\).
\end{proof}

\section{The fixed-basis criterion in rank five}\label{sec:case1}

\subsection{The eight-element obstruction}\label{sec:r8}

Identify \(B=\{e_0,e_1,e_2,e_3,e_4\}\) with the unit vectors in \(\F_2^5\). The simple binary matroid \(R_8\) is obtained by adjoining
\[
 x=(1,1,1,1,0)^{\mathsf T},\qquad
 y=(1,1,1,0,1)^{\mathsf T},\qquad
 z=(1,1,0,1,1)^{\mathsf T}.
\]
The high-incidence coordinates \(e_0,e_1\) occur in all three fundamental circuits and form the unique series pair. The low-incidence coordinates \(e_2,e_3,e_4\) are omitted respectively by \(z,y,x\). Contracting \(e_0\) leaves four unit columns and the columns
\((1,1,1,0)^{\mathsf T},(1,1,0,1)^{\mathsf T},(1,0,1,1)^{\mathsf T}\).
The dual is the Fano plane, so \(R_8/e_0\cong F_7^*\); equivalently, \(R_8^*\) is \(F_7\) with \(111\) doubled relative to the three marked dual-basis points.

For an arbitrary rank-five matroid with basis \(B\), a \emph{marked \(R_8\) restriction} is a restriction to \(B\cup S\), \(|S|=3\), isomorphic to the displayed matroid by a bijection preserving the distinguished basis as a set. In a nonbinary matroid the three fundamental supports alone need not determine this restriction.

The following is the fixed-basis criterion of Wu and Peng \cite[Theorem~3.1]{WPBasis}. We prove it here by generating the short-support cases directly from their dual hyperplanes.

\begin{theorem}\label{thm:rank5-char}
Let \(M\) be any finite matroid of rank five and let \(B\) be a basis of \(M\). Then \(B\) carries an Oh fibre system if and only if no three nonbasis elements \(S\subseteq E\setminus B\) form a marked restriction \((M\mid(B\cup S),B)\cong R_8\).
\end{theorem}

\begin{proof}[Proof of necessity]
In \(R_8\) every basis element is shared and \(S=\{x,y,z\}\) is independent. Thus \(U_S=S\), \(b_S=(1,1,1)\), and \(d_S=2\). The dual restricted to the shared rows is a parallel pair \(\{e_0,e_1\}\) in direct sum with a triangle \(\{e_2,e_3,e_4\}\). Consequently \(K_S\cong U_{1,2}\oplus U_{1,3}\) and \(h(K_S)=(1,3,2)\). Every pair \(T\subset S\) is live with baseline \((2,2)\), hence gap \((1,1)\). All three mixed quadrics fire live pairs. Two of the remaining squares have at most two linear divisors, whereas the fibre needs three. The same argument holds in every extension, since the stratum data depend only on \(M\mid(B\cup S)\).
\end{proof}

Exchanging \(e_4\) for \(y\) gives an avoiding basis of \(R_8\). The three remaining columns now have support sizes \(4,4,3\), while all three marked supports have size four. Indeed, in the new basis
\[
 e_4=e_0+e_1+e_2+y,\qquad x=e_0+e_1+e_2+e_3,\qquad z=e_2+e_3+y .
\]

In fact exactly four of the forty bases are obstructed. The Fano plane has \(28\) bases, \(12\) through a given point \(d\), so doubling \(d\) gives \(40\) bases in \(R_8^*\).
A complementary dual basis has the marked type exactly when the doubled point has coordinates \(111\) in it, or equivalently when its three vectors sum to \(d\).
Of the \(\binom62\) pairs among the six other points, three sum to \(d\). Each remaining pair completes uniquely to a triple with sum \(d\). Such a triple is independent since its sum is nonzero, and it is counted three times. Thus four bases are obstructed and \(36\) are avoiding.
The preimages of the three Fano lines through \(d\) are the four-element hyperplanes of \(R_8^*\). Their complements are the three \(4\)-circuits of \(R_8\), so \(f_4=\binom84-3\). Since \(R_8\) is triangle-free and \(f_5=40\), \eqref{eq:hpoly} gives \(h(R_8)=(1,3,6,10,12,8)\).
In particular \(g_5(R_8)=-4\). A spanning copy alone therefore gives no top-difference sign.

\subsection{A simultaneous rule and the triple census}

Order \(E\setminus B\) by nondecreasing \(|P_i|\), breaking ties once and for all. Use the induced order on each stratum. In increasing order of stratum size, give no fibre to a live stratum and give \(\{\mathbf0\}\) to a rank-zero dead stratum. At a positive-rank dead \(S\), list the degree-\(d_S\) tuples in descending lexicographic order and discard those failing a proper-face test. Take the lexicographically first \(h_{d_S}(K_S)\)-subset of the surviving list whose divisor closure has layer vector \(h(K_S)\). By Lemma~\ref{lem:strata-basic}(3) it suffices to test peaks. The rule looks only at \(M\mid(B\cup S)\) and the order on \(S\); thus its choices agree wherever two larger restrictions share a face.

Singletons are live. For a dead pair \(S=\{i,j\}\), Proposition~\ref{prop:corank2} supplies a pure realization, and no candidate peak can fire a singleton, since
\[
 d_S=|P_i\cap P_j|-2<|P_i\cap P_j|=g_{\{i\},S}(i)
\]
and likewise for \(j\). Thus the rule succeeds on pairs (compare \cite{DKK} and \cite[Theorems~6.7--6.8]{Oh}). A dead five-element stratum has \(d_S=0\); six or more elements cannot be dead. Only positive-rank dead triples and quadruples remain.

For a triple \(S\), the dual \(D=(M\mid(B\cup S))^*\) has rank three on eight elements with basis \(S\). Its simplification is a simple rank-three geometry on \(3\le n\le8\) points. For \(n>3\) one can delete a point outside a basis without lowering rank. Conversely, inserting a point extends a collection of pairwise disjoint old lines, including possible two-point lines, and completes the remaining pairs with ordinary lines. This gives an induction in which isomorphism is tested by preservation of dependent triples. This construction gives \(1,2,4,9,23,68\) geometries on \(3,4,5,6,7,8\) points. Assigning loop counts and positive class weights with total size eight, and marking an independent triple of classes for \(S\), gives the frames in Table~\ref{tab:triples}.

\begin{table}[!htbp]
\centering
\caption{Marked rank-three dual frames for the triple enumeration.}
\label{tab:triples}
\begin{tabular}{@{}lr@{}}
\toprule
Triple stratum outcome & Marked frames\\
\midrule
Live & \(3{,}410\)\\
Dead, rank \(0\) & \(1{,}220\)\\
Dead, rank \(1\), feasible & \(4{,}072\)\\
Dead, rank \(2\), feasible & \(6{,}584\)\\
Dead, rank \(2\), impossible & \(28\)\\
\midrule
Total & \(15{,}314\)\\
\bottomrule
\end{tabular}
\end{table}

The \(28\) impossible frames represent one marked isomorphism class, that of \(R_8\). Running through all tie orders consistent with nondecreasing \(|P_i|\) on the positive-rank dead frames gives \(1{,}772\) distinct ordered numerical records. The rule succeeds on \(1{,}771\), failing only on the record of \(R_8\).

\FloatBarrier
\subsection{Quadruples with long or short supports}

Let \(S\) be a dead quadruple of positive minor rank. Necessarily \(d_S=1\), \(U_S=S\) is independent, all five basis elements are shared, and \(b_S=(1,1,1,1)\). Put \(L=B\cap\cl_M(S)\) and \(\lambda=|L|\). The rank-one minor \(K_S\) has \(\lambda\) loops, so we need \(h_1(K_S)=4-\lambda\) linear monomials. For \(b\in L\), let \(D_b\) be the support on \(S\) of the unique circuit in \(S\cup\{b\}\). A long support can belong to at most one proper triple; this allows us to charge forbidden linear monomials to distinct sets of loops.

\begin{lemma}[Long-support quadruples]\label{lem:quad-long}
If \(|D_b|\ge3\) for every \(b\in L\), then any compatible fibre assignment on proper substrata of \(S\) extends across \(S\).
\end{lemma}

\begin{proof}
Suppose \(b_S+e_i\), for the unit vector \(e_i\), fires a proper nonempty \(T\). If \(i\notin T\), then \(b_T=b_S|_T\), so the private blocks agree on \(T\), \(U_T\subseteq U_S\) is independent, and the residual is \(\mathbf0\in F_T\). Such a face cannot forbid \(e_i\). For \(i\in T\) the gap has weight at most one.

If \(g_{T,S}=\mathbf0\), then \(U_T=T\) is independent. Every \(b\in B\cap\cl_M(T)\) belongs to \(P(T)\), since \(P(T)\) spans \(T\) and \(B\) is independent. These \(b\)'s are precisely the loops of \(K_T\), and each has \(D_b\subseteq T\). The rank and corank formulas therefore give \(h_1(K_T)=|T|-|B\cap\cl_M(T)|\), counting the degree-one layer as empty if \(d_T=0\). Hence \(F_T\) omits exactly \(|B\cap\cl_M(T)|\) coordinates.

If the gap has weight one, it is supported at \(i\). There is one private basis element \(b\) on \(T\), owned by \(i\), and the residual is zero. Failure requires \(T\) to be live, that is, \(T\cup\{b\}\) dependent. Then \(b\in L\) and \(D_b\subseteq T\); this face forbids only \(i\).

Under the support hypothesis, a proper face containing \(D_b\) must be the triple \(T=D_b\). Distinct offending faces thus charge disjoint subsets of \(L\). A face charged with \(k=|\{b\in L:D_b=T\}|\ge1\) forbids at most \(k\) coordinates in the first case and at most one in the second. At most \(\lambda\) coordinates are lost, leaving the required \(4-\lambda\).
\end{proof}

A short support instead specifies a large hyperplane in the dual. Generating this hyperplane first leaves at most three outside points to place. In the next proposition \(H^*\) also denotes the restriction to its ground set, and \(\oplus\{u\}\) denotes adjoining a coloop.

\begin{proposition}[Catalogue-free dual characterization of short-support quadruples]\label{prop:quad-dual}
Let \(N\) be a nine-element rank-five matroid with basis \(B\), independent complement \(S=E\setminus B\), every \(b\in B\) shared by at least two fundamental circuits of \(S\), and some \(b^*\in B\) forming a circuit \(C=D_{b^*}\cup\{b^*\}\) with \(D_{b^*}\subseteq S\) of size \(1\) or \(2\). Then \(N^*\) is a loopless rank-four matroid on nine elements with basis \(S\) and hyperplane \(H^*=E\setminus C\) of size \(7\) or \(6\), obtained as follows:
\begin{enumerate}
\item If \(|D_{b^*}|=1\), write \(C=\{u,w\}\) with \(u\in S\), \(w=b^*\). Then \(H^*\) is a loopless rank-three matroid on \(7\) elements, \(N^*\mid(H^*\cup\{u\})=H^*\oplus\{u\}\), and \(N^*=(H^*\oplus\{u\})+_{\mathcal M}w\) for a nonempty modular cut \(\mathcal M\) of \(H^*\oplus\{u\}\) containing neither \(\varnothing\) nor \(H^*\).
\item If \(|D_{b^*}|=2\), write \(C=\{u,v,w\}\) with \(\{u,v\}=D_{b^*}\subset S\), \(w=b^*\). Then \(H^*\) is a loopless rank-three matroid on \(6\) elements,
\(N^*\mid(H^*\cup\{u,v\})=(H^*\oplus\{u\})+_{\mathcal M_1}v\)
for a nonempty modular cut \(\mathcal M_1\) containing none of \(\varnothing\), \(\{u\}\), or \(H^*\), and \(N^*=N_8+_{\mathcal M_2}w\) for a nonempty modular cut \(\mathcal M_2\) of \(N_8=N^*\mid(H^*\cup\{u,v\})\) containing neither \(\varnothing\) nor \(H^*\).
\end{enumerate}
\end{proposition}

\begin{proof}
The independence of \(B,S\) excludes loops in \(N\), and the fundamental circuits exclude coloops. Thus \(N^*\) is loopless and coloopless of rank four with basis \(S\). The circuit \(C\) is a dual cocircuit, so its complement \(H^*\) is a rank-three flat of size \(9-|C|\). Since \(u\notin H^*\), adjoining \(u\) increases the rank of every subset of \(H^*\) by one.

For each subsequent point \(x\), the flats of the preceding matroid that span \(x\) form its modular cut: an upward closed family closed under intersections of modular pairs. This family determines the extension, since adjoining \(x\) to \(X\) increases rank exactly when \(\cl(X)\) is not in the cut \cite[Theorem~7.2.3]{Oxley}. The cut contains the full preceding ground set because the extension preserves rank; in particular the empty cut is not admissible. Excluding \(\varnothing\) rules out a loop, and excluding \(H^*\) keeps \(x\) outside that hyperplane. In the second case \(\{u\}\) is a flat before \(v\) is added; excluding it makes \(u,v\) independent, as required for the basis \(S\).
\end{proof}

Parallel-class weightings of the simple rank-three geometries on \(3\) through \(7\) points give, up to isomorphism, \(70\) loopless rank-three matroids of size \(7\) and \(25\) of size \(6\). Check~2 records \(2{,}702\) intermediate cut extensions in the first case. In the second case, enumeration of \(\mathcal M_1\) modulo \(\Aut(H^*)\) gives \(183\) nonisomorphic pairs \((N_8,H^*)\). The subsequent cut enumeration records \(73{,}263\) intermediate extensions, retaining candidates for bases \(S\) with \(S\cap C=D_{b^*}\) and the elements of \(B\setminus\{w\}\) already shared. The counts \(2{,}702\) and \(73{,}263\) count retained intermediate labelled cut extensions, not isomorphism classes of nine-element matroids.

Finally, use
\[
 \rank_N(X)=|X|-4+\rank_{N^*}(E\setminus X)
\]
to extract primal stratum data, and run through all admissible tie orders. Check~2 gives \(141{,}459\) distinct ordered records. The lexicographic rule succeeds on \(141{,}409\); all \(50\) failures contain an \(R_8\) triple. There are no new failures. With Lemma~\ref{lem:quad-long} and the triple census, this proves sufficiency in Theorem~\ref{thm:rank5-char}.

\begin{remark}
Pullagurla's result \cite[Proposition~6]{Pullagurla} identifies the obstructing matroid among those on at most eight elements.
The additional issue on a larger ground set is simultaneous compatibility, since distinct quadruples can share a triple.
Using the induced order on every face makes the fibre chosen on that triple the same in both quadruples.
\end{remark}

\section{Cogirth when every basis meets the obstruction}\label{sec:cogirth}

Let \(\mathcal S_5\) denote the class of finite \emph{simple} rank-five matroids \(P\) such that every basis \(B\) extends to a marked restriction \((P\mid(B\cup S),B)\cong R_8\). Simplicity matters for the connectivity conclusion: loops and parallel copies preserve saturation but not \(3\)-connectivity. The class is infinite. For \(k\ge1\), a projective transformation takes any basis of \(\PG(4,2^k)\) to the coordinate basis, where the binary columns of Section~\ref{sec:r8} exhibit \(R_8\).

\begin{theorem}[Cogirth and structure of \(\mathcal S_5\)]\label{thm:cogirth}
Every \(P\in\mathcal S_5\) is \(3\)-connected, satisfies \(c^*(P)\ge6\) and \(|E(P)|\ge\max(12,c^*(P)+6)\), and has at least \(7\) distinct simple parallel classes in \(P/e\) for every \(e\in E(P)\).
\end{theorem}

\begin{proof}
A connected spanning restriction \(R_8\) in a simple matroid makes \(P\) connected and coloopless. Suppose \((A,C)\) is a \(2\)-separation. Both sides have at least two elements and hence rank at least two, with \(\rank(A)+\rank(C)=6\). Take \(\rank(C)\ge\rank(A)\), so \(\rank(C)\ge3\), and extend a basis of \(C\) to a basis \(B\) of \(P\). A nonbasis point in \(C\) cannot use a basis point in \(A\) in its fundamental circuit. Since \(B\cap A\ne\varnothing\) and every such basis point is used by at least two witness columns, \(A\) contains at least three points of the marked \(R_8\) at \(B\); so does \(C\). Restriction cannot increase the connectivity of this partition. In the rank-three dual \(R_8^*\), both sides have rank at least two (only one point is doubled), and connectivity at most one forces both ranks to be two. Two lines would then cover the Fano simplification, which is impossible.

For any \(e\), take a witness at a basis containing \(e\). Since \(R_8\) is simple and triangle-free, \(R_8/e\) is simple on seven points, giving at least seven classes in \(P/e\). Deleting the series pair from \(R_8\) leaves six points of rank four, contained in a hyperplane of \(P\). Thus \(|E(P)|\ge c^*(P)+6\).

It remains to rule out small hyperplane complements. Let \(H\) be a hyperplane, \(W=E(P)\setminus H\), \(w=|W|\), and \(I\) a basis of \(H\). For distinct \(a,b\in W\), both \(I\cup\{a\}\) and \(I\cup\{b\}\) are bases. Write \(D_{ab}=D_{ba}\subseteq I\) for the support on \(I\) of the unique circuit in \(I\cup\{a,b\}\). Join \(a,b\) in a graph \(G_I\) if \(|D_{ab}|=3\). The reason to record precisely these edges is that they detect the witness columns using \(a\) at the basis \(I\cup\{a\}\):
\begin{enumerate}
\item Such a column \(b\) lies outside \(H\) and omits one element of \(I\), giving \(|D_{ab}|=3\). For two such columns \(b,c\) omitting distinct \(u,v\in I\), the witness contains the \(4\)-circuit \(\{b,c,u,v\}\). Thus \(D_{bc}=\{u,v\}\) and \(b,c\) are not adjacent.
\item A high-incidence \(a\) has three pairwise nonadjacent witness neighbors.
\item A low-incidence \(a\) has two nonadjacent witness neighbors, with connecting support \(\{u,v\}\). The third column omits \(a\) and completes \(I\) to a spanning \(5\)-circuit \(J\) in \(H\).
\end{enumerate}
These deductions use only the marked restriction. If \(w\le3\), minimum degree two is incompatible with every vertex having two nonadjacent neighbors.

For \(w=4\), the complement of \(G_I\) is a matching and must have at least two edges, so \(G_I\cong C_4\). Its diagonals have support size two. No vertex can be high-incidence, and hence \(H\) contains a spanning \(5\)-circuit \(J\). Vary \(I\) through \(I_i=J\setminus\{i\}\), \(i\in J\). For each \(\{a,b\}\subset W\), let \(Q_{ab}=(P/\{a,b\})\mid J\). This has rank three because \(P\) is simple and \(J\cup\{a\}\) spans. Each \(I_i\) spans \(Q_{ab}\); thus \(Q_{ab}^*\) is loopless of rank two, described by a partition \(\pi_{ab}\) of \(J\) into at least two parallel classes. Write \(X_i(\pi_{ab})\) for the block of \(i\). For \(l\ne i\),
\begin{align*}
 l\in D_{ab}(I_i)
 &\iff \rank_P((J\setminus\{i,l\})\cup\{a,b\})=5\\
 &\iff \{i,l\}\text{ is a basis of }Q_{ab}^*
 \iff l\notin X_i(\pi_{ab}).
\end{align*}
Thus \(D_{ab}(I_i)=J\setminus X_i(\pi_{ab})\). At \(w=4\) every support has size two or three, so each partition has shape \(2+3\). Each pair is a \(3\)-edge in exactly two of the five graphs. This gives \(2\binom42=12\) edges in all, whereas five copies of \(C_4\) require \(20\). Hence \(c^*(P)\ge5\).

Suppose \(w=5\). If a basis \(I\) of \(H\) belonged to no spanning \(5\)-circuit, every vertex would need three pairwise nonadjacent neighbors. Each member of such an independent triple could have at most two neighbors outside it, contradicting minimum degree three. Inspection of the \(2^{10}\) five-vertex graphs likewise gives zero such graphs. Fix a spanning \(5\)-circuit \(J=\{0,1,2,3,4\}\) in \(H\). The partitions \((\pi_{ab})_{\{a,b\}\subset W}\) defined above must satisfy two conditions:
\begin{itemize}
\item \emph{Transitivity.} For each \(\{i,l\}\subset J\), membership of \(i,l\) in the same block of \(\pi_{ab}\) means
\(\rank_P((J\setminus\{i,l\})\cup\{a,b\})<5\). The contracted triple \(J\setminus\{i,l\}\) is independent in \(H\), and neither \(a\) nor \(b\) becomes a loop. The condition therefore says that \(a,b\) are parallel in this contraction. On adjoining equality, it defines a transitive relation on \(W\) for each of the ten pairs \(\{i,l\}\).
\item \emph{Witness rule.} For every \(i\in J\), \(a\in W\), there are distinct \(b,c\in W\setminus\{a\}\) and distinct \(u,v\in J\setminus\{i\}\) with
\[
 X_i(\pi_{ab})=\{i,u\},\qquad X_i(\pi_{ac})=\{i,v\},\qquad
 X_i(\pi_{bc})=J\setminus\{u,v\}.
\]
\end{itemize}
Relabel \(W\) and \(J\setminus\{0\}\) so that at \(i=0\), \(a=0\) uses \(b=1,c=2\) with \(u=1,v=2\); this labels one witness and assumes no automorphism. Check~3 searches the \(51\) nontrivial partitions of \(J\) per edge, using transitivity bitmasks and degree and witness pruning. It visits \(18{,}158\) nodes at \(w=5\), and \(20\) nodes in the cross-check at \(w=4\), with zero solutions in both cases. Consequently \(c^*(P)\ge6\) and \(|E(P)|\ge c^*(P)+6\ge12\).
\end{proof}

\section{Circuit decompositions and a cogirth bound}\label{sec:harris}

We first isolate the part of the independence complex of a deletion that does not survive contraction (compare Duval \cite{Duval}). Its pieces are indexed by circuits, so that signs in smaller contractions can later be used term by term.

\begin{lemma}[Circuit decomposition for nonloops]\label{lem:circuit-id}
Let \(M\) be a finite matroid of rank \(r\ge1\) and let \(e\in E(M)\) be a nonloop. Then
\begin{equation}\label{eq:circuit-id}
 H_M(t)-H_{M/e}(t)=\sum_{C\ni e}t^{|C|-1}H_{M/C}(t),
\end{equation}
where the sum ranges over all circuits \(C\) of \(M\) containing \(e\). If \(e\) is not a coloop, the left-hand side equals \(H_{M\setminus e}(t)-(1-t)H_{M/e}(t)\). Consequently, for \(0\le j<r\),
\begin{equation}\label{eq:g-nesting}
 g_j(M)-g_j(M/e)=\sum_{C\ni e}g_{j-|C|+1}(M/C).
\end{equation}
\end{lemma}

\begin{proof}
For a coloop both sides of \eqref{eq:circuit-id} vanish. Otherwise an independent set \(I\) of \(M\setminus e\) fails to be independent in \(M/e\) precisely when \(I\cup\{e\}\) contains a unique circuit \(C\ni e\). Then \(I=(C\setminus\{e\})\sqcup J\), where \(J\) ranges freely over the independent sets of \(M/C\), since \(C\setminus\{e\}\) is a basis of \(C\). Writing \(F_N(x)=\sum_{I\in\mathcal I(N)}x^{|I|}\), we get
\[
 F_{M\setminus e}(x)-F_{M/e}(x)
 =\sum_{C\ni e}x^{|C|-1}F_{M/C}(x).
\]
Substitute \(x=t/(1-t)\) and multiply by \((1-t)^r\). Since \(\rank(M/C)=r-|C|+1\), the right-hand side becomes that of \eqref{eq:circuit-id}, and the left becomes \(H_{M\setminus e}-(1-t)H_{M/e}=H_M-H_{M/e}\). Multiplication by \(1-t\) and coefficient extraction give \eqref{eq:g-nesting}; for \(j<r\), any nonnegative index \(j-|C|+1\) is strictly below \(\rank(M/C)\).
\end{proof}

For a coloopless rank-\(r\) matroid, Brown and Colbourn \cite{BrownColbourn} obtained \(h_{r-1}\le r h_r\), and Swartz \cite[Theorem~6.6, \(i=1\)]{Swartz2004} proved \(h_{r-1}\le (r-1)h_r+1\).
To retain the cogirth \(c\) in the coefficient of \(h_r\), we compare bases with one internally active element to bases with none.
At \(c=2\), \eqref{eq:harris} recovers the Brown--Colbourn bound, and Swartz's estimate is tighter when \(h_r>1\). For \(r\ge2\) and \(c\ge3\), the coefficient \(r/(c-1)\) in \eqref{eq:harris} is at most \(r-1\).
In particular \(c\ge6\) gives \(h_4\le h_5\) in rank five.
In terms of the dual \(N=M^*\), the inequality reads
\[
 (\operatorname{girth}(N)-1)[y]T_N(1,y)
 \le \operatorname{corank}(N)\,T_N(1,0).
\]

\begin{theorem}[Sharp cogirth activity bound]\label{thm:harris}
Let \(M\) be any finite matroid of rank \(r\ge1\) with cogirth \(c=c^*(M)\ge2\). Then
\begin{equation}\label{eq:harris}
 h_{r-1}(M)\le\frac{r}{c-1}\,h_r(M).
\end{equation}
Consequently, for every finite matroid \(M\) of rank \(r\ge1\) and every \(1\le j\le r\),
\begin{equation}\label{eq:sign-bound}
 c^*(M)\ge j+1\quad\Longrightarrow\quad g_j(M)\ge0,
\end{equation}
and for every nonloop \(e\in E(M)\) and \(0\le j<r\),
\begin{equation}\label{eq:univ-nest}
 c^*(M)\ge j\quad\Longrightarrow\quad g_j(M/e)\le g_j(M)
\end{equation}
(with \(c^*(M)\ge\max(2,j-1)\) already sufficient in \eqref{eq:univ-nest} when \(M\) is simple and \(j\ge2\)).
\end{theorem}

\begin{proof}
Fix a basis \(B\), and give the elements of \(E\) independent uniform priorities \(U_x\) on \([0,1]\), inducing a strict order almost surely. For \(b\in B\), let \(R_b=C^*(b,B)\setminus\{b\}\) be its replacement set and put \(Y_b=\min_{x\in R_b}U_x\). Since \(|R_b|\ge c-1\ge1\),
\[
 \E[Y_b]=\frac{1}{|R_b|+1}=\frac{1}{|C^*(b,B)|}\le\frac1c.
\]
Given all nonbasis priorities, \(b\) is internally active precisely when \(U_b<Y_b\), and these events are conditionally independent over \(b\in B\). With \(Z=\prod_{b'\in B\setminus\{b\}}(1-Y_{b'})\), this gives
\[
 \Prb(\mathrm{IA}(B)=\{b\})=\E[Y_bZ],\qquad
 \Prb(\mathrm{IA}(B)=\varnothing)=\E[(1-Y_b)Z].
\]

On the product of nonbasis priority spaces, \(Y_b\) is nondecreasing and \(Z\) nonincreasing in each coordinate, regardless of overlaps among replacement sets. For functions \(f,g\) of these opposite monotonicities, fix all but one coordinate and take independent copies \(u,u'\) of that coordinate. Then
\[
 \E_u[fg]-\E_u[f]\E_u[g]
 =\tfrac12\E_{u,u'}[(f(u)-f(u'))(g(u)-g(u'))]\le0.
\]
The partial expectations retain their respective monotonicities in the other coordinates; induction gives \(\E[fg]\le\E[f]\E[g]\). Applying this Harris inequality, we obtain
\begin{align*}
 \E[Y_bZ]&\le\E[Y_b]\E[Z]\le \tfrac1c\E[Z],\\
 \E[(1-Y_b)Z]&\ge(1-\E[Y_b])\E[Z]\ge(1-\tfrac1c)\E[Z].
\end{align*}
Thus \(\Prb(\mathrm{IA}(B)=\{b\})\le\Prb(\mathrm{IA}(B)=\varnothing)/(c-1)\). Summing over \(b\) and then \(B\) gives
\[
 \E[\#\{B:|\mathrm{IA}(B)|=1\}]
 \le\frac{r}{c-1}\E[\#\{B:\mathrm{IA}(B)=\varnothing\}].
\]

For every strict order, the basis-activity partition of the independence complex \cite{Bjorner} gives
\(\#\{B:|\mathrm{IA}(B)|=r-i\}=h_i(M)\).
Indeed, assign an independent set to its lexicographically first extending basis. The sets assigned to \(B\) form the interval \([B\setminus\mathrm{IA}(B),B]\): omitting a passive element permits a smaller replacement, and a smaller extending basis would, by fundamental-circuit exchange at its first differing element, give such a replacement. The interval contributes \(t^{r-|\mathrm{IA}(B)|}\) to \eqref{eq:hpoly}. This proves \eqref{eq:harris}. Equality holds for \(U_{1,c}^{\oplus r}\), with \(H(t)=(1+(c-1)t)^r\) and \(g_r=(c-1)^{r-1}(c-r-1)\).

For \eqref{eq:sign-bound}, induct on rank. At \(j=r\), cogirth at least \(r+1\) gives \(h_{r-1}\le h_r\) by \eqref{eq:harris}. At \(1\le j<r\), choose a nonloop \(e\); then
\[
 g_j(M)=g_j(M/e)+\sum_{C\ni e}g_{j-|C|+1}(M/C).
\]
Every positive-rank contraction on the right has smaller rank and cogirth at least \(j+1\). Induction, together with \(g_0=1\) and the negative-index convention, gives the sign. Finally every circuit through \(e\) has size at least two, or at least three in a simple matroid. The largest index in the sum in \eqref{eq:g-nesting} is therefore at most \(j-1\), or \(j-2\), respectively. Applying \eqref{eq:sign-bound} proves \eqref{eq:univ-nest} and its simple variant.
\end{proof}

\section{Macaulay shadow arithmetic and the rank-four lemma}\label{sec:rank4}

\subsection{Subadditivity of the upper-shadow deficit}

To bound growth we count missing monomials rather than present ones. A single line gives a defect whose shadow is easy to compute on a block of variables. To combine several lines, the blocks need not fit disjointly: the following numerical subadditivity suffices. The inequalities are classical Macaulay--Hulett arithmetic \cite{Macaulay,Hulett}; we give the proof.

\begin{lemma}[Macaulay--Hulett arithmetic]\label{lem:mac-arith}
For every integer \(d\ge1\) and all nonnegative integers \(a,b\),
\begin{align}
 F_d(a)+F_d(b)&\le F_d(a+b),\label{eq:mac-super}\\
 F_d(a)+F_d(b)&\le F_d(m)+F_d(a+b-m)
 \quad\left(m=\binom{s}{d},\ s\ge d,\ a,b\le m\le a+b\right).
 \label{eq:mac-cap}
\end{align}
Consequently, for all \(v,j\ge1\), the upper-shadow deficit
\[
 \Phi_v^{(j)}(D)=\binom{v+j}{j+1}
 -F_j\left(\binom{v+j-1}{j}-D\right)
\]
is subadditive:
\(\Phi_v^{(j)}(D_1+D_2)\le\Phi_v^{(j)}(D_1)+\Phi_v^{(j)}(D_2)\)
for all nonnegative integers \(D_1,D_2\) with \(D_1+D_2\le\binom{v+j-1}{j}\).
\end{lemma}

\begin{proof}
Induct on \(d\) for both inequalities. For \(d=1\), \(F_1(x)=\binom{x+1}{2}\); moving one unit from \(b\) to \(a\ge b\ge1\) increases the sum by \(a+1-b>0\). Continue until \(b=0\), or until \(a=m\) for the capped inequality.

For \(d\ge2\), assume \(a\ge b>0\), with \(a<m\) in the capped case. Write
\[
 a=\binom ud+A,\quad 0\le A<\binom u{d-1},
 \qquad
 b=\binom wd+B,\quad 0<B\le\binom w{d-1}.
\]
Here \(u\ge d\) and \(d-1\le w\le u\); for \(b\) we take the largest leading binomial \emph{strictly} below \(b\), allowing \(\binom{d-1}{d}=0\). In each expansion \(F_d\) raises the leading binomial and adds \(F_{d-1}\) of the remainder. At \(B=\binom w{d-1}\) this is Pascal's identity, also for \(w=d-1\). Put \(m_0=\binom u{d-1}\), so \(A<m_0\) and \(B\le m_0\).
\begin{itemize}
\item If \(A+B<m_0\), set \(a'=a+B\), \(b'=\binom wd\). The gain in \(F_d(a)+F_d(b)\) is
\(F_{d-1}(A+B)-F_{d-1}(A)-F_{d-1}(B)\ge0\) by \eqref{eq:mac-super} in degree \(d-1\).
\item If \(A+B\ge m_0\), set \(a'=\binom{u+1}{d}\), \(b'=\binom wd+A+B-m_0\). The remainder satisfies \(0\le A+B-m_0<B\le\binom w{d-1}\), and
\(F_d(a')=\binom{u+1}{d+1}+F_{d-1}(m_0)\). The gain is
\[
 F_{d-1}(m_0)+F_{d-1}(A+B-m_0)-F_{d-1}(A)-F_{d-1}(B)\ge0
\]
by \eqref{eq:mac-cap} in degree \(d-1\).
\end{itemize}
In both cases \(a'>a\) at fixed sum. If \(a<m=\binom sd\), then \(u\le s-1\) and \(a'\le\binom{u+1}{d}\le m\). Iteration reaches the desired endpoint. Taking \(m=\binom{v+j-1}{j}\), \(a=m-D_1\), \(b=m-D_2\) in \eqref{eq:mac-cap} gives subadditivity.
\end{proof}

By Macaulay's theorem and compression, \(\Phi_v^{(j)}(D)\) is the minimum degree-\((j+1)\) upward shadow of \(D\) degree-\(j\) monomials in \(v\) variables. Let \(S\) be simple and coloopless of rank \(d\in\{4,5\}\) on \(n\) points, and put \(v=n-d-1\).
Write \(D_3=\binom{v+2}{3}-g_3(S)\) and \(D_4=\binom{v+3}{4}-g_4(S)\).
A line \(L\) of size \(s_L\ge3\) contains \(\binom{s_L}{3}\) dependent triples. The four-sets containing such a triple number \((n-s_L)\binom{s_L}{3}+\binom{s_L}{4}\). No four-set is counted for two lines, and every other dependent four-set is a \(4\)-circuit. Since the coefficient of \(f_3\) in \(g_4\) is \(-(d-2)\), the first-difference formula gives
\begin{equation}\label{eq:simple-d3d4}
 D_3=\sum_L\binom{s_L}{3},\qquad
 D_4=\sum_L\left[(v+3-s_L)\binom{s_L}{3}+\binom{s_L}{4}\right]+Q_4,
\end{equation}
where \(Q_4\) counts \(4\)-circuits. These counting identities hold for either sign of \(g_3(S)\).
If \(v=0\), then \(S\cong U_{d,d+1}\) and \(g_3(S)=g_4(S)=0\).

For the shadow estimate, suppose \(v\ge1\) and \(g_3(S)\ge0\). Then \(0\le D_3\le\binom{v+2}{3}\).
The coloopless rank-\((d-2)\) contraction by \(L\) has at least \(d-1\) nonloops, so \(n-s_L\ge d-1\) and \(s_L-2\le v\). The \(\binom{s_L}{3}\) cubics on \(s_L-2\) variables have upward shadow in \(v\) variables of size
\[
 (v-s_L+2)\binom{s_L}{3}+\binom{s_L+1}{4}
 =(v+3-s_L)\binom{s_L}{3}+\binom{s_L}{4}.
\]
Summing over the lines and using minimality and subadditivity gives \(D_4\ge\Phi_v^{(3)}(D_3)\), or
\begin{equation}\label{eq:simple-g4}
 g_4(S)\le F_3(g_3(S)).
\end{equation}
The same inequality holds in the case \(v=0\) considered above.

\subsection{Low-rank preliminaries and the rank-four \(O\)-sequence lemma}

We first prove the cubic bound without invoking the \(g\)-element theorem \cite{Swartz2003}. In all parallel-class arguments in this subsection we discard loops, which affect neither \(H\) nor \(g\).

\begin{itemize}
\item \emph{At least \(d+1\) classes.}
Let \(M\) have rank \(d\ge3\), with \(k\ge d+1\) classes of sizes \(a_1,\dots,a_k\), and set \(m=\sum_i a_i\), \(v=m-d-1\). Since \(\sum_i(a_i-1)=m-k\le v\), allocate disjoint blocks of \(a_i-1\) variables among \(v\) variables. Forbid all quadrics internal to a block. The surviving linear and quadratic layers have sizes
\[
 g_1(M)=v,\qquad g_2(M)=\binom{v+1}{2}-\sum_i\binom{a_i}{2}\ge0.
\]
The cubic shadow of the quadrics from block \(i\) has size
\[
 (v-a_i+1)\binom{a_i}{2}+\binom{a_i+1}{3}
 =v\binom{a_i}{2}-2\binom{a_i}{3}.
\]
These shadows are disjoint, since a cubic cannot use two variables, counted with multiplicity, in each of two disjoint blocks. Their sizes give exactly the parallel-repetition defects in \(g_3(M)\). Thus \(g_3(M)+L\) cubics survive, where \(L\ge0\) counts dependent triples on three distinct classes. Retaining \(\max(0,g_3(M))\) of the surviving cubics realizes \((1,g_1,g_2,\max(0,g_3))\), even in the presence of coloops.

\item \emph{Three classes in coloopless rank three.}
Here \(V\cong\bigoplus_{i=1}^3 U_{1,1+A_i}\) with \(A_i\ge1\), so \(H_V(t)=\prod_i(1+A_it)\). Take the ordinary commutative tensor product \(D=\bigotimes_{i=1}^3(\mathbb Q\oplus V_i)\) over \(\mathbb Q\), where \(V_i\) is square-zero of dimension \(A_i\) in degree one. This algebra is generated by \(D_1=\bigoplus_i V_i\), has \(D_0=\mathbb Q\), and has Hilbert series \(H_V\). Choose \(0\ne v_i\in V_i\) and put \(\ell=v_1+v_2+v_3\). If \(\ell\sum_i u_i=0\) for \(u_i\in V_i\), its \(V_i\otimes V_j\) components give
\[
 u_i\otimes v_j+v_i\otimes u_j=0\qquad(i<j).
\]
Projecting modulo \(\mathbb Qv_i\) in the \(i\)-factor shows that \(u_i=s_iv_i\) for each \(i\). Thus \(s_i+s_j=0\) for every pair, forcing all \(s_i=0\) in characteristic zero. Multiplication by \(\ell\) is injective from \(D_1\) to \(D_2\), and also from \(D_0\) to \(D_1\) since \(\ell\ne0\). Hence the standard graded quotient \(Q=D/(\ell)\) has \(\dim Q_j=g_j(V)\) for \(j=0,1,2\), while
\[
 \dim Q_3=h_3(V)-\rank(\ell:D_2\to D_3)\ge\max(0,g_3(V)).
\]
Macaulay's theorem applied to \(Q\) gives
\(\max(0,g_3(V))\le\dim Q_3\le F_2(g_2(V))\); its lower layers already satisfy Macaulay growth.
\end{itemize}

Thus top-clipped \(g(V)\) is an \(O\)-sequence for every coloopless rank-three matroid \(V\), and \(g(V)\) itself is an \(O\)-sequence exactly when \(g_3(V)\ge0\). We record three consequences and related sign facts.

\begin{enumerate}
\item \emph{The subtop sign in rank three.}
In coloopless rank three, \(g_2\ge0\) by the block construction for at least four classes; for three classes of reduced sizes \(A,B,C\ge1\), it is \(AB+BC+CA-A-B-C\ge0\). Also \(g_1\ge0\) in every coloopless matroid of positive rank.

\item \emph{Rank-four nesting and extension monotonicity.}
For a coloopless rank-four matroid \(T\) and a nonloop \(p\),
\begin{equation}\label{eq:r4-nest}
 g_i(T)\ge g_i(T/p)\qquad(0\le i\le3).
\end{equation}
In \eqref{eq:g-nesting} at \(i=3\), a parallel pair accesses \(g_2\) in coloopless rank three, a triangle \(g_1\) in coloopless rank two, and a \(4\)-circuit \(g_0=1\); the lower indices are nonnegative as well. In a rank-preserving nonloop extension \(T+e\), deletion--contraction increases \(g_3\) by \(g_2((T+e)/e)\ge0\). Thus \(g_3\) cannot decrease in spanning extensions of a coloopless rank-four restriction.

\item \emph{The simple rank-four sign criterion.}
For a simple coloopless rank-four \(S\), one has \(g_3(S)\ge0\) except for \(S\cong U_{2,3}\oplus U_{2,B+2}\), \(B\ge1\), when \(g_3(S)=-1\) and \(g_4(S)=-B<0\).

Indeed, a \(5\)-circuit gives a coloopless spanning \(U_{4,5}\) with \(g_3=0\), so Fact~2 applies. For a \(4\)-circuit \(C\), colooplessness supplies two points \(x,y\notin\cl_S(C)\). Either point extends a basis of \(C\) to rank four, and deleting an element of \(C\) preserves its rank. Thus \(S_0=S\mid(C\cup\{x,y\})\) is simple and coloopless of rank four on six points.
If \(\tau\) is its number of triangles, then \(f_1=6\), \(f_2=15\), and \(f_3=20-\tau\). Thus
\[
 g_3(S_0)=f_3-3f_2+6f_1-10=(20-\tau)-3\cdot15+6\cdot6-10=1-\tau .
\]
The complement of a triangle is a three-element parallel class in the loopless rank-two dual.
Two such classes would exhaust its six elements, giving \(S_0\cong U_{2,3}\oplus U_{2,3}\), which has no \(4\)-circuit.
Since \(C\) is a circuit of \(S_0\), we have \(\tau\le1\), and Fact~2 gives \(g_3(S)\ge g_3(S_0)\ge0\).

In the remaining case all circuits are triangles. Two nontrivial lines cannot meet: choosing two points other than the intersection on each produces a \(4\)-circuit. Colooplessness and rank four now give \(S\cong U_{2,A+2}\oplus U_{2,B+2}\), with \(A,B\ge1\). Put \(X=\binom{A+1}{2}\), \(Y=\binom{B+1}{2}\). Expanding \((1+At+Xt^2)(1+Bt+Yt^2)\) gives
\[
 g_3=X(B-1)+Y(A-1)-AB
 \ge A(B-1)+B(A-1)-AB=(A-1)(B-1)-1.
\]
This is nonnegative for \(A,B\ge2\); for \(A=1\) the expansion gives \(g_3=-1\), \(g_4=-B\), and the case \(B=1\) is symmetric.
\end{enumerate}

\begin{lemma}[Rank-four \(O\)-sequence lemma]\label{lem:rank4}
Let \(R\) be a finite matroid of rank four with at least five simple parallel classes and \(g_3(R)\ge0\) (whether \(R\) is coloopless or has coloops). Then the top-clipped sequence \((1,g_1(R),g_2(R),g_3(R),\max(0,g_4(R)))\) is an \(O\)-sequence.
\end{lemma}

\begin{proof}
The block construction gives the layers through degree three. Only a positive \(g_4(R)\) requires a further bound. If \(R\) has a coloop, then \(g_4(R)=-h_3(R)\le0\).

Suppose \(R\) is coloopless but \(\si(R)\) has a coloop. Its class splits off, giving \(R=V\oplus U_{1,A+1}\) with \(A\ge1\) and \(V\) coloopless of rank three. Now \(H_R=H_V(1+At)\), so
\[
 g_j(R)=g_j(V)+Ag_{j-1}(V)\quad(j\le3),\qquad
 g_4(R)=Ag_3(V)-h_3(V).
\]
If \(g_3(V)<0\), then \(g_4(R)\le0\). Otherwise \(g(V)\) is an \(O\)-sequence. Multiply a realizing ideal by the ideal \(\{1,y_1,\dots,y_A\}\) on disjoint variables, taking all pairwise products. This gives the required lower layers and \(Ag_3(V)=g_4(R)+h_3(V)\) quartics. Trim the quartics to \(\max(0,g_4(R))\).

It remains to start from a coloopless \(S=\si(R)\) and add parallel copies. At an addition \(T'=T+\text{copy at }p\), deletion--contraction gives
\[
 (1-t)H_{T'}=(1-t)H_T+t(1-t)H_{T/p},
 \qquad g_j(T')=g_j(T)+g_{j-1}(T/p)\quad(0\le j\le4).
\]
Suppose \(g_3(T)\ge0\) and top-clipped \(g(T)\) is an \(O\)-sequence. The coloopless rank-three matroid \(T/p\) also has top-clipped \(g\) an \(O\)-sequence. For the two clipped sequences take compressed ideals \(\mathcal A,\mathcal B\), respectively, on one alphabet. By \eqref{eq:r4-nest} and \(g_3(T)\ge0\), clipping \(g_3(T/p)\) preserves containment \(\mathcal B\subseteq\mathcal A\). For a fresh \(x\), the ideal \(\mathcal A\cup x\mathcal B\) has the correct layers through degree three, and
\[
 \max(0,g_4(T))+\max(0,g_3(T/p))\ge g_4(T')
\]
quartics. Trim its top layer. Also \(g_3(T')=g_3(T)+g_2(T/p)\ge g_3(T)\ge0\), so the step can be repeated.

If \(g_3(S)\ge0\), the block construction and \eqref{eq:simple-g4} start this induction. If \(g_3(S)<0\), the sign criterion gives \(g_4(S)<0\). As long as \(g_3(T)<0\), the change in \(g_4\) is \(g_3(T/p)\le g_3(T)<0\). Thus at the first \(T_0\) with \(g_3(T_0)\ge0\), which exists by the hypothesis on \(R\), we still have \(g_4(T_0)<0\). Its clipped quartic layer is zero and its lower layers are supplied by the block construction, since the number of classes has not changed. This starts the induction at \(T_0\).
\end{proof}

\section{Triangle splitting, core sign certificate, and quintic growth}\label{sec:quintic}

\subsection{Plane overlaps and the triangle split}

In a triangle-free simple rank-five matroid, each dependent four-set spans a unique rank-three plane, and the five-sets containing a four-circuit can likewise be counted plane by plane. With triangles, two intersecting lines \(L,L'\) in a plane \(F\) may contribute the same five-set. The overlap subtraction is
\[
 A_F=\sum_{L\cap L'=\{p\}}
       \binom{|L|-1}{2}\binom{|L'|-1}{2},
\]
summed over unordered pairs of lines in \(F\).

\begin{remark}\label{rem:overlap}
For a five-point plane of two triangles meeting at a point, there is one \(4\)-circuit (\(Q_F=1\)) and one duplicated five-set (\(A_F=1\)). After the full single-line quintic shadows have been charged, the residual defect at \(F\) is
\((n-7)Q_F-A_F=n-8=v-2\), strictly less than \(\Phi_v^{(4)}(1)=v\), where \(v=n-6\). This persists at arbitrarily large cogirth: truncate the direct sum of \(F\) and arbitrarily many free points to rank five. Thus isolated plane charging does not give \(g_5\le F_4(g_4)\) in the presence of triangles.
\end{remark}

Instead of allocating the overlap, we remove a triangle point and separate its two contraction contributions. Let \(T\) be simple and coloopless of rank five with triangle \(\{e,p,q\}\). Put
\[
 A=T\setminus e,\qquad B=(T/e)\setminus q,\qquad V=T/\{e,q\}.
\]
Then \(A\) has rank five, and \(p,q\) are parallel in the coloopless rank-four matroid \(T/e\). Hence \(B\) has rank four, \(V\) is coloopless of rank three, and deletion--contraction twice gives
\begin{equation}\label{eq:tri-split}
 H_T(t)=H_A(t)+tH_B(t)+t^2H_V(t).
\end{equation}
To realize this identity on first differences by three layers of monomials, we need containment between the corresponding ideals.

\begin{lemma}[Triangle nesting via injective circuit matching]\label{lem:tri-nest}
Let \(T\) be a simple coloopless rank-five matroid with triangle \(\{e,p,q\}\), and define \(A,B,V\) as above. Then
\begin{equation}\label{eq:tri-nest}
 g_i(A)\ge g_i(B)\quad(0\le i\le4),\qquad
 g_i(B)\ge g_i(V)\quad(0\le i\le3).
\end{equation}
Moreover, if \(g_4(A)\ge0\), \(g_3(B)\ge0\), and the top-clipped vectors of \(g(A),g(B),g(V)\) are \(O\)-sequences, then the top-clipped vector of \(g(T)\) is an \(O\)-sequence.
\end{lemma}

\begin{proof}
By parallelism \(B/p\) agrees with \(V\) up to loops and relabelling. The only possible coloop of \(B\) is \(p\): any newly created coloop \(x\) after deleting \(q\) would give a \(2\)-cocircuit \(\{x,q\}\) of \(T/e\), which cannot meet the circuit \(\{p,q\}\) just once. If \(p\) is a coloop, \(H_B=H_V\); otherwise \eqref{eq:r4-nest} gives \(g_i(B)\ge g_i(V)\) for \(i\le3\).

For the first inequality, apply \eqref{eq:circuit-id} to \((T,e)\) and \((T/e,q)\). Using \(t(H_{T/e}-H_V)=H_B-(1-t)H_{T/e}\), we get
\begin{align*}
 H_A-(1-t)H_{T/e}
 &=\sum_{\substack{C\ni e\\ C\text{ circuit of }T}}t^{|C|-1}H_{T/C},\\
 H_B-(1-t)H_{T/e}
 &=\sum_{\substack{D\ni q\\ D\text{ circuit of }T/e}}t^{|D|}H_{(T/e)/D}.
\end{align*}
We match each \(D\) in the second sum to a \(C\) in the first, preserving the summand.

If \(D\) is independent in \(T\), minimal dependence in \(T/e\) makes \(C=D\cup\{e\}\) a circuit of \(T\). It has \(|C|-1=|D|\) and the required closure \(\cl_T(D\cup\{e\})\).

If \(D\) is dependent in \(T\), every proper subset is independent, so \(D\) is a circuit and
\(\rank_T(D)=|D|-1\), \(\rank_T(D\cup\{e\})=|D|\). In particular \(e\notin\cl_T(D)\). Also \(p\notin D\), since the circuit \(\{p,q\}\) of \(T/e\) belongs to the preceding case. Put \(X=D\setminus\{q\}\) and \(C=X\cup\{e,p\}\). Now \(X\cup\{e\}\) is independent, while \(q\in\cl_T(X)\) and \(p\in\cl_T(\{e,q\})\) make \(C\) dependent. The set \(X\cup\{p\}\) is independent, for \(p\in\cl_T(X)=\cl_T(D)\) would imply \(e\in\cl_T(\{p,q\})\subseteq\cl_T(D)\). Finally, if \(J\subsetneq X\) and \(p\in\cl_T(J\cup\{e\})\), then \(q\in\cl_T(J\cup\{e\})\). Since \(q\notin\cl_T(J)\), exchange would give \(e\in\cl_T(J\cup\{q\})\subseteq\cl_T(D)\), again impossible. Thus \(C\) is a circuit, with \(|C|-1=|D|\). The triangle gives
\(\cl_T(C)=\cl_T(D\cup\{e\})\), since each side spans the omitted triangle point.

The two images are distinguished by membership of \(q\); one recovers \(D\) as \(C\setminus\{e\}\) or \((C\setminus\{e,p\})\cup\{q\}\), respectively. Equal closures give identical contractions on the complement of the common flat, with only loops elsewhere. Thus \(H_{T/C}=H_{(T/e)/D}\) for matched terms, and
\[
 H_A-H_B=\sum_{C\text{ unmatched}}t^{|C|-1}H_{T/C}.
\]
Multiplying by \(1-t\) gives \(g_i(A)-g_i(B)=\sum_{C\text{ unmatched}}g_{i-|C|+1}(T/C)\) for \(0\le i\le4\). Simplicity gives \(|C|\ge3\). The largest indices used are \(2\) in coloopless rank three for a triangle, \(1\) in coloopless rank two for a \(4\)-circuit, and \(0\) for a \(5\)-circuit. Section~\ref{sec:rank4} gives nonnegativity throughout, proving \eqref{eq:tri-nest}.

Take compressed ideals \(\mathcal A,\mathcal B,\mathcal V\) for the three top-clipped sequences on a common alphabet. By \eqref{eq:tri-nest} and \(g_4(A),g_3(B)\ge0\), clipping preserves \(\mathcal V\subseteq\mathcal B\subseteq\mathcal A\). With a fresh \(x\),
\[
 \mathcal M=\mathcal A\cup x\mathcal B\cup x^2\mathcal V
\]
is therefore an order ideal. For \(0\le i\le4\) its layer size is \(g_i(A)+g_{i-1}(B)+g_{i-2}(V)=g_i(T)\) by \eqref{eq:tri-split}. All clipped terms occur in degree \(5=4+1=3+2\), giving
\(\max(0,g_5(A))+\max(0,g_4(B))+\max(0,g_3(V))\ge g_5(T)\).
Trimming to \(\max(0,g_5(T))\) proves the claim.
\end{proof}

\subsection{A sign certificate from a spanning \(R_8\)}\label{sec:core-cert}

The subtop signs in Lemma~\ref{lem:tri-nest} do not hold for arbitrary triangle deletions. For example, take \(T=U_{2,3}\oplus V_0\), where \(V_0\) consists of two triangles meeting at a point; splitting the \(U_{2,3}\) triangle gives \(g_4(A)=-2\) and \(g_3(B)=-1\). We shall keep a fixed spanning \(R_8\) during deletion. Its binary representation bounds the dependencies created by contracting an outside point, even when that point has no representation.

\begin{proposition}[\(R_8\) core sign certificate and persistence]\label{prop:core}
Let \(T\) be any simple rank-five matroid containing a spanning restriction \(N\cong R_8\), and let \(e\in E(T)\setminus E(N)\). Put \(K=(T/e)\mid E(N)\). Then:
\begin{enumerate}
\item \(K\) is coloopless of rank four with at least five simple parallel classes, \(g_3(K)\ge0\), and \(g_3(U)\ge0\) for every spanning extension \(U\) of \(K\).
\item If \(p,q\in E(N)\) are distinct and parallel in \(K\), then \(K\setminus q\) has at least five simple classes, \(g_3(K\setminus q)\ge0\), and \(g_3(U)\ge0\) for every spanning extension \(U\) of \(K\setminus q\).
\item Every simple spanning extension \(U\) of \(N\) is coloopless and satisfies \(g_4(U)\ge2\).
\end{enumerate}
\end{proposition}

\begin{proof}
Simplicity of \(T\) gives eight nonloops in \(K\), of rank four since \(N\) spans \(e\). A flat of \(K\) is a flat of \(N\) and its rank in \(N\) is at most one larger. In particular a coloop of \(K\) would also be a coloop of \(N\), so \(K\) is coloopless. As \(N\) is simple and triangle-free, its rank-two flats have size at most two. Its rank-three flats are triangle-free restrictions of \(F_7\) and have size at most four. Thus the parallel classes of \(K\) have size at most two and its rank-two flats have size at most four.

If \(K\) is simple, the only eight-point exception to the simple rank-four sign criterion is \(U_{2,3}\oplus U_{2,5}\), with a five-point line. This is excluded, so \(g_3(K)\ge0\) and Fact~2 of Section~\ref{sec:rank4} gives persistence.

Otherwise fix a parallel pair \(p,q\) of \(K\). Then \(\{e,p,q\}\) is a triangle of \(T\). In the binary representation of \(N\) alone, put \(b=p+q\) and project \(N\) modulo \(b\) to obtain \(K_{\mathrm{bin}}\). We claim that for \(J\subseteq E(N)\),
\begin{equation}\label{eq:rank-comp}
 e\in\cl_T(J)\ \Longrightarrow\ b\in\operatorname{span}_{\F_2}(J),
 \qquad\text{and hence}\qquad
 \rank_K(J)\ge\rank_{K_{\mathrm{bin}}}(J).
\end{equation}
Indeed, if \(J\) spans \(e\) and one of \(p,q\), it spans both, so its binary span contains \(p+q\). If \(J\) spans \(e\) but neither \(p\) nor \(q\), then \(q\in\cl_T(J\cup\{p\})\) gives \(\rank_N(J\cup\{p,q\})=\rank_N(J)+1\). Modulo the binary span of \(J\), the images of \(p,q\) are nonzero in the same one-dimensional space, hence equal. This proves the implication, and the contraction rank formula gives the comparison.

Write the high pair as \(h,h'\), the low basis coordinates as \(l_1,l_2,l_3\), and put \(z=h+h'+l_1+l_2+l_3\). The other six points form the low pairs \(\{l_i,l_i+z\}\). The seven nonzero binary cycles of the nullity-three core are the three \(4\)-circuits formed by two low pairs and the four \(5\)-circuits formed by \(h,h'\) and one member of each low pair, with an odd number of shifted choices \(l_i+z\).

In \(K_{\mathrm{bin}}\setminus q\), let \(u\) count parallel pairs and \(L\) dependent triples on three distinct classes. The pairs complete \(\{p,q\}\) to \(4\)-circuits in \(N\). The triples are precisely the complements of \(\{p,q\}\) in \(5\)-circuits containing both: triangle-freeness of \(N\) rules out a triple of distinct classes containing \(p\). The cycle list gives
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Type of \(\{p,q\}\) in \(N\) & \(u\) & \(L\) & \(4-2u-L\)\\
\midrule
\(\{h,h'\}\) & \(0\) & \(4\) & \(0\)\\
One high, one low-pair member & \(0\) & \(2\) & \(2\)\\
A whole low pair \(\{l_i,l_i+z\}\) & \(2\) & \(0\) & \(0\)\\
Members of distinct low pairs & \(1\) & \(1\) & \(1\)\\
\bottomrule
\end{tabular}
\end{center}
By \eqref{eq:rank-comp}, \(K\setminus q\) has \(u'\le u\) parallel pairs, all binary parallel pairs. Thus \(K\) has at most \(1+u\le3\) such pairs, leaving at least \(8-3=5\) classes in both \(K\) and \(K\setminus q\). For the number \(L'\) of dependent triples on three distinct classes of \(K\setminus q\), we claim
\begin{equation}\label{eq:L-prime}
 L'\le L+(u-u').
\end{equation}
Every such triple is dependent in \(K_{\mathrm{bin}}\setminus q\). Unless counted by \(L\), it contains a binary pair \(\{s,t\}\) not parallel in \(K\), and a third point \(w\ne q,s,t\). The flat \(F_0=\cl_T(\{p,q,s,t\})\) has rank three, contains \(e\), and meets \(N\) in precisely those four points by the rank-three flat bound. Also \(F_1=\cl_T(\{s,t,w,e\})\) has rank three. Both flats contain the rank-three set \(\{s,t,e\}\), since \(s,t\) are not parallel in \(K\). Thus \(F_0=F_1\), forcing \(w=p\). Each of the \(u-u'\) uncollapsed pairs accounts for at most one extra triple, proving \eqref{eq:L-prime}.

On seven nonloops of rank four there are now \(u'\) doubletons and \(7-2u'\) singletons, with \(v=7-5=2\). The cubic count of Section~\ref{sec:rank4} gives
\[
 g_3(K\setminus q)=\binom43-2u'-L'
 =4-2u'-L'\ge (4-2u-L)+(u-u')\ge0.
\]
Restoring \(q\) gives \(g_3(K)=g_3(K\setminus q)+g_2(K/q)\ge0\), since \(K/q\) is coloopless of rank three. Fact~2 gives persistence for \(K\), and for \(K\setminus q\) if the latter is coloopless.

Otherwise its only coloop is \(p\), by circuit--cocircuit orthogonality as in Lemma~\ref{lem:tri-nest}. Then \(E(N)\setminus\{p,q\}\) has rank three in \(K\) and at most four in \(N\). Colooplessness of \(N\) forces \(\{p,q\}\) to be its unique series pair \(\{h,h'\}\). Modulo \(h+h'\) the six remaining binary points are
\[
 l_1,\ l_2,\ l_3,\ l_2+l_3,\ l_1+l_3,\ l_1+l_2,
\]
representing \(M(K_4)\), with no rank-two flat larger than three. By \eqref{eq:rank-comp}, the same size bound holds in \(M_6=K\setminus\{h,h'\}\), so \(c^*(M_6)\ge3\).

Add the points of a spanning extension of \(K\setminus q\) one at a time, ignoring loops. While \(p\) remains a coloop, each addition extends the rank-three part \(U_3\); its cogirth stays at least \(c^*(M_6)\), since a hyperplane meets a spanning restriction in a nonspanning set. The increment in \(g_3\) is \({g_2((U_3+y)/y)}\), which is nonnegative by \eqref{eq:sign-bound}. At the first addition \(y\) eliminating the coloop \(p\), including a parallel copy of \(p\), the new matroid \(U'+y\) is coloopless. Its increment \(g_2((U'+y)/y)\) is nonnegative by the coloopless rank-three sign. All subsequent additions preserve colooplessness. This proves (1) and (2).

Finally \(N\) is spanning and coloopless, so every simple spanning extension is coloopless. Start at \(g_4(N)=12-10=2\). Each addition \(U'\to U'+e\) contributes \(g_3((U'+e)/e)\ge0\) by (1), since the contraction extends the corresponding \(K\). This proves (3).
\end{proof}

\subsection{Quintic growth for simple extensions of \(R_8\)}\label{sec:quintic-thm}

\begin{theorem}\label{thm:quintic}
If \(T\) is any simple rank-five matroid containing \(R_8\) as a spanning restriction, then the top-clipped sequence \((1,g_1(T),g_2(T),g_3(T),g_4(T),\max(0,g_5(T)))\) is an \(O\)-sequence.
\end{theorem}

\begin{proof}
Fix \(N\cong R_8\) in \(T\) and induct on \(|E(T)\setminus E(N)|\). Proposition~\ref{prop:core}(3) gives colooplessness and \(g_4(T)\ge2\).

\emph{Triangle-free case.}
Put \(n=|E(T)|\ge8\), \(v=n-6\ge2\). Then
\[
 g_1=v,\qquad g_2=\binom{v+1}{2},\qquad g_3=\binom{v+2}{3},
 \qquad 0<g_4\le\binom{v+3}{4}=F_3(g_3).
\]
Every dependent four-set is a circuit spanning a unique plane \(F\), so the quartic defect is
\[
 D_4=\binom{v+3}{4}-g_4=\sum_F\binom{|F|}{4}\le\binom{v+3}{4}.
\]
Two \(4\)-circuits in a five-set share an independent triple and therefore span the same plane. Thus five-sets containing a \(4\)-circuit partition by plane, with count
\((n-|F|)\binom{|F|}{4}+\binom{|F|}{5}\) per plane; all other dependent five-sets are \(5\)-circuits, counted by \(Q_5\). Since \(g_5=f_5-2f_4+3f_3-4f_2+5f_1-6\), we get
\[
 D_5=\binom{v+4}{5}-g_5
 =\sum_F\left[(v+4-|F|)\binom{|F|}{4}+\binom{|F|}{5}\right]+Q_5.
\]
The coloopless rank-two contraction \(T/F\) has at least three nonloops, giving \(n-|F|\ge3\) and \(|F|-3\le v\). The \(\binom{|F|}{4}\) quartics on a block of \(|F|-3\) variables have quintic shadow in \(v\) variables of size
\[
 (v-|F|+3)\binom{|F|}{4}+\binom{|F|+1}{5}
 =(v+4-|F|)\binom{|F|}{4}+\binom{|F|}{5}.
\]
Minimality and subadditivity of \(\Phi_v^{(4)}\) give \(D_5\ge\Phi_v^{(4)}(D_4)\), or \(g_5\le F_4(g_4)\), as required.

\emph{Triangle case.}
Since \(N\) is triangle-free, choose a triangle \(\{e,p,q\}\) with \(e\notin E(N)\), labelling \(q\) outside \(N\) if either remaining point lies outside. Form \(A=T\setminus e\), \(B=(T/e)\setminus q\), \(V=T/\{e,q\}\).
\begin{itemize}
\item \(A\) is simple and contains \(N\) with fewer outside points. Induction realizes its clipped sequence and Proposition~\ref{prop:core}(3) gives \(g_4(A)\ge2\).
\item \(B\) is a spanning extension of \(K=(T/e)\mid E(N)\) if \(q\notin E(N)\), and of \(K\setminus q\) if \(p,q\in E(N)\). Proposition~\ref{prop:core}(1)--(2) gives at least five classes and \(g_3(B)\ge0\), so Lemma~\ref{lem:rank4} realizes its clipped sequence.
\item \(V\) is coloopless of rank three, so Section~\ref{sec:rank4} realizes its clipped sequence.
\end{itemize}
Lemma~\ref{lem:tri-nest} now gives the conclusion for \(T\).
\end{proof}

\section{Nested colex lift and proof of Theorem~\ref{thm:main}}\label{sec:lift}

We recall the parallel-extension lemma of Wu and Peng \cite[Lemma~1]{WPBinary}, stated there for arbitrary simple matroids.
An independent set in a parallel extension determines the classes in which an extra copy was chosen.
Contracting those classes gives the corresponding term of its \(h\)-polynomial.
We describe the monomial construction because division by a variable marking an extra copy is exactly where nesting is needed.

\begin{lemma}[Nested colex parallel-extension lift]\label{lem:lift}
Let \(P\) be a simple matroid of rank \(r\). For every independent set \(I\) of \(P\), put \(d_I=r-|I|\) and \(g_I=g(P/I)\). Suppose that for every independent \(I\):
\begin{enumerate}
\item \(\deg H_{P/I}=d_I\) (equivalently, \(P/I\) is coloopless when \(d_I\ge1\));
\item \(g_I\) is an \(O\)-sequence; and
\item \(g_{I\cup\{e\},j}\le g_{I,j}\) for all \(0\le j<d_I\) whenever \(e\notin I\) and \(I\cup\{e\}\) is independent.
\end{enumerate}
Then every matroid \(M\) obtained from \(P\) by replacing each point \(e\in E(P)\) with a nonempty parallel class of size \(1+a_e\) (\(a_e\ge0\)), and adjoining arbitrarily many loops, has a pure \(O\)-sequence realizing \(h(M)\).
\end{lemma}

\begin{proof}
Delete loops. Let \(X_I\) be the compressed ideal on \(x_1,x_2,\dots\) with layers \(g_{I,0},\dots,g_{I,d_I}\); for \(|I|=r\), \(X_I=\{1\}\). By (3), \(X_{I\cup\{e\}}\subseteq X_I\) for each independent enlargement. Adjoin one common variable \(z\) and put
\[
 D_I=\{uz^c:u\in X_I,\ 0\le c\le d_I-\deg u\}.
\]
This is an order ideal, and each monomial extends by a power of \(z\) to degree \(d_I\). Its layer size in degree \(j\le d_I\) is \(\sum_{k=0}^j g_{I,k}=h_j(P/I)\), with \(h_{d_I}>0\) by (1). Both the inclusion of the \(X_I\)'s and the decreasing degree bounds give \(D_{I\cup\{e\}}\subseteq D_I\).

Introduce \(a_e\) new variables \(y_{e,1},\dots,y_{e,a_e}\) for the extra copies in class \(e\). Set
\[
 \mathcal M=\bigcup_{I\in\mathcal I(P)}
 \left\{\left(\prod_{e\in I}y_{e,k_e}\right)m:
      1\le k_e\le a_e\ (e\in I),\ m\in D_I\right\}.
\]
A slice with an empty choice range contributes nothing. Division by \(x_i\) or \(z\) stays in the slice; division by \(y_{e,k_e}\) uses \(D_I\subseteq D_{I\setminus\{e\}}\). Every monomial extends to degree \(|I|+d_I=r\), so \(\mathcal M\) is pure. The \(y\)-factors determine the slice and the copy choices, giving degree polynomial
\[
 \sum_{I\in\mathcal I(P)}t^{|I|}\left(\prod_{e\in I}a_e\right)H_{P/I}(t).
\]
On the matroid side each independent \(J\) of \(P\) lifts to
\(\prod_{e\in J}(1+a_e)=\sum_{I\subseteq J}\prod_{e\in I}a_e\)
independent sets of \(M\). Substitution in \eqref{eq:hpoly} and summation first over \(I\) give
\begin{align*}
 H_M(t)
 &=\sum_{I\in\mathcal I(P)}t^{|I|}\left(\prod_{e\in I}a_e\right)
   \sum_{K\in\mathcal I(P/I)}t^{|K|}(1-t)^{r-|I|-|K|}\\
 &=\sum_{I\in\mathcal I(P)}t^{|I|}\left(\prod_{e\in I}a_e\right)H_{P/I}(t).
\end{align*}
Thus \(\mathcal M\) realizes \(h(M)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let \(P=\si(M)\). Simplification preserves rank; each basis \(B\) projects bijectively to a basis \(\bar B\), and every basis of \(P\) lifts. A marked \(R_8\) at \(B\) uses no loop and at most one representative per parallel class, since \(R_8\) is simple. It therefore projects to a marked \(R_8\) at \(\bar B\). Conversely, a marked restriction at \(\bar B\) lifts at the prescribed \(B\) by choosing representatives of its three nonbasis classes. Thus \(M\) has an avoiding basis exactly when \(P\notin\mathcal S_5\).

\emph{Case 1: \(P\notin\mathcal S_5\).}
Take an avoiding basis of \(M\). Theorem~\ref{thm:rank5-char} gives a fibre system and Theorem~\ref{thm:oh} gives a pure realization. In particular, a disconnected simplification, or one with a coloop, cannot contain the connected coloopless spanning \(R_8\) and falls in this case. The same inference from disconnectedness of \(M\) itself would be incorrect: adjoining a loop to \(\PG(4,2)\), for instance, leaves a saturated simplification.

\emph{Case 2: \(P\in\mathcal S_5\).}
We check the hypotheses of Lemma~\ref{lem:lift}.
\begin{enumerate}
\item By Theorem~\ref{thm:cogirth}, \(c^*(P)\ge6\). Every contraction \(P/I\) of positive rank \(d_I=5-|I|\) has cogirth at least six, hence is coloopless and has \(\deg H_{P/I}=d_I\). At \(|I|=5\), \(H_{P/I}=1\).
\item Since \(6\ge d_I+1\), Theorem~\ref{thm:harris} gives \(g_{I,j}\ge0\) for \(0\le j\le d_I\) in positive rank and gives \(g_{I\cup\{e\},j}\le g_{I,j}\) for \(0\le j<d_I\) at each independent enlargement. In particular top clipping changes nothing.
\item The \(O\)-sequence assertion follows by rank:
\begin{itemize}
\item For \(|I|=5,4\) the sequences are \((1)\) and \((1,g_{I,1})\), respectively.
\item For \(|I|=3\), the parallel-class sizes \(a_i\) of \(P/I\) give
\[
 g_{I,2}=\binom{g_{I,1}+1}{2}-\sum_i\binom{a_i}{2}
 \le F_1(g_{I,1}).
\]
\item For \(|I|=2\), use the coloopless rank-three criterion of Section~\ref{sec:rank4} and \(g_{I,3}\ge0\).
\item For \(I=\{e\}\), Theorem~\ref{thm:cogirth} gives at least seven classes in \(P/e\). Apply Lemma~\ref{lem:rank4}, using \(g_{I,3},g_{I,4}\ge0\).
\item For \(I=\varnothing\), the simple matroid \(P\) contains a spanning \(R_8\). Apply Theorem~\ref{thm:quintic} and \(g_5(P)\ge0\).
\end{itemize}
\end{enumerate}
Lemma~\ref{lem:lift} now realizes \(h(M)\) for all parallel multiplicities and all added loops, including disconnected matroids such as \(\PG(4,2)\oplus U_{0,1}\).
\end{proof}

\section{Finite enumerations and the formal proof}\label{sec:verify}

The Python program \href{https://github.com/zxcipo753/stanley-conjecture-all-rank-five-matroids/blob/main/verify_all.py}{\texttt{verify\_all.py}} tests the fibre rule on triples and quadruples (Checks~1 and~2) and excludes a five-element hyperplane complement (Check~3).
Table~\ref{tab:verify} also lists six supplementary tests.

\emph{Formal proof of Theorem~\ref{thm:main}.}
Starting from the rank axioms on a finite set, the Lean~4 theorem \texttt{stanley\_rank5\_unconditional} gives, in rank five, a pure order ideal with degree polynomial \eqref{eq:hpoly}.
For an avoiding basis, Lean proves sufficiency in Theorem~\ref{thm:rank5-char} by constructing compatible fibres directly.
For the cogirth bound in Theorem~\ref{thm:cogirth}, it verifies a refutation tree for the partition arrays at \(w=5\).
It then proves the sign, growth and nesting conditions for the lift in Lemma~\ref{lem:lift}. The proof uses no Python output as a hypothesis.

\begin{table}[!htbp]
\centering
\small
\caption{Proof enumerations (Checks 1--3) and supplementary tests (Checks 4--9).}
\label{tab:verify}
\begin{tabularx}{\linewidth}{@{}c >{\raggedright\arraybackslash}p{0.20\linewidth} >{\raggedright\arraybackslash}X@{}}
\toprule
Check & Result & Scope\\
\midrule
1 & Thm.~\ref{thm:rank5-char} &
\(15{,}314\) marked triple frames and \(1{,}772\) positive-rank ordered records. The \(28\) obstructed frames form one marked class.\\
2 & Thm.~\ref{thm:rank5-char} &
\(70\) seven-element and \(25\) six-element dual hyperplanes. All \(50\) failures among \(141{,}459\) ordered records contain an \(R_8\) triple.\\
3 & Thm.~\ref{thm:cogirth} &
No all-high-incidence graph on five vertices. The partition search finds no solution at \(w=4\) or \(w=5\) (\(20\) and \(18{,}158\) nodes).\\
4 & Sec.~\ref{sec:rank4} &
\(30{,}516\) tests of \eqref{eq:mac-super}--\eqref{eq:mac-cap}, \(122{,}874\) of \(\Phi_v^{(j)}\), and \(24\) matroid tests of \eqref{eq:simple-d3d4}.\\
5 & Secs.~\ref{sec:harris}--\ref{sec:rank4} &
\(2{,}001\) direct-sum tuples, \(100\) extensions of \(U_{2,3}\oplus U_{2,B+2}\) (\(24\) with \(g_3<0\)), and \(41\) coloop splits.\\
6 & Prop.~\ref{prop:core} &
All \(1{,}278\) labelled simple \(R_8+e\) cuts give \(\min g_3(K)=1\) and \(\min g_3(K\setminus q)=0\) over the applicable cases.\\
7 & Sec.~\ref{sec:quintic} &
Circuit matchings on \(\F_4\) examples with \(U_{2,4}\) and \(S_8\) minors, a nonrepresentable ten-point example, and \(40\) extensions of \(R_8\).\\
8 & Sec.~\ref{sec:lift} &
\(\PG(4,q)\) for \(q=2,3,4,5,8\), the \(370\) flats of \(\PG(4,2)\setminus L\) for a line \(L\), and an explicit pure ideal for an asymmetric parallel extension of \(U_{5,11}\).\\
9 & Secs.~\ref{sec:prelim}--\ref{sec:case1} &
Staircase ideals for all \(229\) corank-two classes on at most nine elements. Full ideals \(P^*(\mathcal F)\) and exterior sets \(\mathcal D_S\) on \(70\) rank-five examples.\\
\bottomrule
\end{tabularx}
\end{table}

\FloatBarrier
\subsection*{Completeness of the enumerations}

\begin{enumerate}
\item \emph{Unused primal basis points (Check~1).}
Independence of \(U_T\cup X\), with \(X\) a subset of the shared rows of \(T\subseteq S\), is equivalent to the complement spanning the dual. An unused primal basis point has dual fundamental support disjoint from \(T\), by basis exchange. It is therefore in the dual closure of \(S\setminus T\), which is already in the complement. Omitting the unused point does not change the test.

\item \emph{The rank-three test (Check~2).}
Independence of \(S\) in the primal is equivalent to \(B\) spanning the rank-four dual.
The four elements of \(B\setminus\{w\}\) lie in the hyperplane \(H^*\), and \(w=b^*\) lies outside it.
Thus they must have rank three, which can be tested before adding \(w\).

\item \emph{Modular-cut prefix search (Check~2).}
Consider an admissible nonempty modular cut \(\mathcal M\) containing the current closed family. On the path to \(\mathcal M\), choose the earliest candidate flat of \(\mathcal M\) not yet present. Upward closure and modular-pair intersection after this choice stay inside \(\mathcal M\); no earlier skipped candidate on this path can be introduced. Thus prefix pruning removes duplicate paths without losing the canonical path to any admissible cut.

\item \emph{Orbit keys (Check~2).}
The ranks on subsets avoiding \(v\) in \(N_8\) are fixed by \(H^*\oplus\{u\}\). Ranks on subsets containing \(v\) therefore determine the entire labelled extension. Canonicalizing this half-table under \(\Aut(H^*)\), acting with the outside labels fixed, identifies only isomorphic pairs \((N_8,H^*)\). Interchanging the two outside points introduces no missing distinction: over a subset of \(H^*\), either outside point alone increases rank by one.

\item \emph{Partial witnesses (Check~3).}
The search tests a vertex \(a\in W\) only after all edges incident to \(a\) have been assigned.
If a chord between two possible witness neighbors is still unassigned, the pair remains eligible.
A vertex is rejected only when the currently assigned edges exclude every possible witness.
\end{enumerate}

\subsection*{Tests on explicit matroids}

\emph{Monomial-level tests (Check~9).}
The staircase test covers all \(229\) corank-two isomorphism classes on at most nine elements; coloops are removed before Proposition~\ref{prop:corank2} is applied, without changing \(H\) or corank. Separately, the single-pass descending-lexicographic rule, with no backtracking between strata, constructs the full sets \(P^*(\mathcal F)\) and \(\mathcal D_S\) on \(70\) rank-five matroids with distinct rank signatures. The examples include Vam\'os coextensions and cuts; examples from the non-Pappus, non-Desargues, and Fano configurations; \(\F_4\)-extensions with \(S_8\) and \(U_{2,4}\) minors; and \(R_8\) plus a free point, with failure on the \(R_8\) basis and success on an avoiding basis. They also include asymmetric parallel weightings with loops and coloops, sparse paving matroids, and \(50\) distinct \(\F_3/\F_4\) four-point-line matroids. The tests check downward closure, purity in degree \(d\), the degree sequence \(h(M)\), and the disjoint stratum product \eqref{eq:stratum-prod}.

\emph{Nonrepresentable examples (Checks~6--7).}
Check~6 treats all \(1{,}278\) labelled simple rank-preserving single-point extensions \(R_8+e\), including \(56\) unordered (\(112\) oriented) parallel-pair incidences, \(15\) unordered uncollapsed nonbinary incidences, and one unordered coloop incidence on \(\{h,h'\}\). For Check~7, the minor \(R_8/e_0\cong F_7^*\) forces characteristic two in any representation. Normalize the five basis columns and the first coordinates of \(x,y,z\); the three \(4\)-circuits equate the entries of the witness columns on their common support, leaving all nonzero entries equal to \(1\) up to row and column rescaling. A representing extension point must therefore annihilate the binary normal of every included hyperplane. If an omitted hyperplane has normal in the \(\F_2\)-span of these normals, its normal must also vanish on that point, a contradiction over every field. Of the \(1{,}278\) cuts, \(965\) satisfy this obstruction. A principal line extension of one of them gives the ten-point nonrepresentable test matroid with triangles.

\section*{Author contributions and use of AI}

Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, and take responsibility for the content of the paper. An AI assistant (Antigravity) contributed to proof exploration, verification scripting, Lean 4 formalization, and manuscript drafting.


\begin{thebibliography}{99}

\bibitem{Bjorner}
A.~Bj\"orner,
The homology and shellability of matroids and geometric lattices,
in \emph{Matroid Applications}, Encyclopedia Math.\ Appl.\ \textbf{40},
Cambridge Univ.\ Press, Cambridge, 1992, pp.~226--283.

\bibitem{BMMNZ}
M.~Boij, J.~Migliore, R.~M.~Mir\'o-Roig, U.~Nagel, and F.~Zanello,
\emph{On the Shape of a Pure \(O\)-Sequence},
Mem.\ Amer.\ Math.\ Soc.\ \textbf{218} (2012), no.~1024.

\bibitem{BrownColbourn}
J.~I.~Brown and C.~J.~Colbourn,
Non-Stanley bounds for network reliability,
\emph{J.~Algebraic Combin.} \textbf{5} (1996), 13--36.
\doi{10.1023/A:1022484229443}.

\bibitem{CKV}
A.~Constantinescu, T.~Kahle, and M.~Varbaro,
Generic and special constructions of pure \(O\)-sequences,
\emph{Bull.\ Lond.\ Math.\ Soc.} \textbf{46} (2014), 924--942.

\bibitem{DKK}
J.~A.~De~Loera, Y.~Kemper, and S.~Klee,
\(h\)-vectors of small matroid complexes,
\emph{Electron.\ J.\ Combin.} \textbf{19} (2012), no.~1, Paper~14.

\bibitem{Duval}
A.~M.~Duval,
A common recursion for Laplacians of matroids and shifted simplicial complexes,
\emph{Doc.\ Math.} \textbf{10} (2005), 583--618.

\bibitem{HSZ}
H.~T.~H\`a, E.~Stokes, and F.~Zanello,
Pure \(O\)-sequences and matroid \(h\)-vectors,
\emph{Ann.\ Comb.} \textbf{17} (2013), 495--508.

\bibitem{Hulett}
H.~A.~Hulett,
A generalization of Macaulay's theorem,
\emph{Comm.\ Algebra} \textbf{23} (1995), 1249--1263.

\bibitem{KS}
S.~Klee and J.~A.~Samper,
Lexicographic shellability, matroids, and pure order ideals,
\emph{Adv.\ in Appl.\ Math.} \textbf{67} (2015), 1--19.

\bibitem{Macaulay}
F.~S.~Macaulay,
Some properties of enumeration in the theory of modular systems,
\emph{Proc.\ London Math.\ Soc.\ (2)} \textbf{26} (1927), 531--555.

\bibitem{MR}
D.~Mayhew and G.~F.~Royle,
Matroids with nine elements,
\emph{J.\ Combin.\ Theory Ser.\ B} \textbf{98} (2008), 415--431.

\bibitem{Merino}
C.~Merino,
The chip firing game and matroid complexes,
in \emph{Discrete Models: Combinatorics, Computation, and Geometry (Paris, 2001)},
Discrete Math.\ Theor.\ Comput.\ Sci.\ Proc., AA, 2001, pp.~245--256. \doi{10.46298/dmtcs.2278}.

\bibitem{MNRV}
C.~Merino, S.~D.~Noble, M.~Ram\'irez-Ib\'a\~nez, and R.~Villarroel-Flores,
On the structure of the \(h\)-vector of a paving matroid,
\emph{European J.\ Combin.} \textbf{33} (2012), 1787--1799.

\bibitem{OhCotrans}
S.~Oh,
Generalized permutohedra, \(h\)-vectors of cotransversal matroids and pure \(O\)-sequences,
\emph{Electron.\ J.\ Combin.} \textbf{20} (2013), no.~3, Paper~14.

\bibitem{Oh}
S.~Oh,
Relaxed coparking functions and Stanley's conjecture for matroid \(h\)-vectors,
preprint (2026), \href{https://arxiv.org/abs/2609.17446}{\texttt{arXiv:2609.17446}}.

\bibitem{Oxley}
J.~Oxley,
\emph{Matroid Theory}, 2nd ed.,
Oxford University Press, Oxford, 2011.

\bibitem{Pullagurla}
A.~R.~Pullagurla,
Suho Oh fibre systems and pure \(O\)-sequences for corank-\(3\) matroids: weighted classes and bounded-line cosimple duals (computer-assisted),
preprint (2026), \doi{10.5281/zenodo.24908685}.

\bibitem{Schweig}
J.~Schweig,
On the \(h\)-vector of a lattice path matroid,
\emph{Electron.\ J.\ Combin.} \textbf{17} (2010), Note~3.

\bibitem{Stanley}
R.~P.~Stanley,
Cohen--Macaulay complexes,
in \emph{Higher Combinatorics}, NATO Adv.\ Study Inst.\ Ser., Ser.\ C \textbf{31},
Reidel, Dordrecht, 1977, pp.~51--62.

\bibitem{Swartz2003}
E.~Swartz,
\(g\)-elements of matroid complexes,
\emph{J.\ Combin.\ Theory Ser.\ B} \textbf{88} (2003), 369--375.

\bibitem{Swartz2004}
E.~Swartz,
Lower bounds for \(h\)-vectors of \(k\)-CM, independence, and broken circuit complexes,
\emph{SIAM J.\ Discrete Math.} \textbf{18} (2004), 647--661.

\bibitem{WPBinary}
P.~Wu and Q.~Peng,
Pure \(O\)-sequences for rank-five binary matroids and graphic matroids of rank at most six,
preprint (2026), \doi{10.5281/zenodo.25064759}.

\bibitem{WPBasis}
P.~Wu and Q.~Peng,
Pure \(O\)-sequences for rank-five matroids, graphic matroids of rank at most eight, and spanning-tree obstructions,
preprint (2026), \doi{10.5281/zenodo.25068834}.

\end{thebibliography}
\end{document}